\documentclass[11pt]{amsart}
\renewcommand{\baselinestretch}{1.20}
\rmfamily{\fontsize{12pt}{\baselineskip}\selectfont}
\usepackage{color}
\usepackage{amsthm}
\usepackage{hyperref}
\usepackage[shortlabels]{enumitem}

\usepackage{tikz}
\usepackage{tikz-3dplot}

\usepackage{amsmath,amssymb}
\usetikzlibrary{arrows.meta}

\usepackage{subcaption}
\usepackage{graphicx}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\newtheorem{remark}{Remark}[section]

\numberwithin{equation}{section}

\allowdisplaybreaks
\usepackage{lineno}


\begin{document}

	\title[Local gradient estimates for stable one-phase Bernoulli solutions]{Local gradient estimates for stable one-phase Bernoulli solutions and an application to rigidity}
		
			\author[Z. Du]{Zhuoran Du}
		\address{School of Mathematics, Hunan University, Changsha, Hunan, China.}
		\email{duzr@hnu.edu.cn}
	
	\author[C.   Gui]{Changfeng Gui}
	\address{Department of  Mathematics,
		University of Macau,  Taipa,
		Macau SAR 519000, China.}
	\email{changfenggui@um.edu.mo}
	
	\author[K. Wang]{Kelei Wang}
	\address{School of Mathematics and Statistics, Wuhan University, Wuhan, China.}
	\email{wangkelei@whu.edu.cn}

	\author[W. Yang]{Wen Yang}
	\address{Department of  Mathematics,
		University of Macau,  Taipa,
		Macau SAR 519000, China.}
	\email{wenyang@um.edu.mo}
	
	\author[M. Zhao]{Mingfeng Zhao}
	\address{School of  Mathematics, Southwestern
		University of Finance and Economics,  Chengdu 611130,  China.}
	\email{mingfengzhao@swufe.edu.cn}

	\begin{abstract}
		We prove two local gradient estimates for classical stable solutions of
		the one-phase Bernoulli problem in every dimension $n\geq2$. Let $u$
		be such a solution in $B_R$ and let $\Omega=\{u>0\}$. For any unit
		vector $e$, let
		$A=R^{-n/2}\|\min\{|Du-e|,|Du+e|\}\|_{L^2(\Omega\cap B_R)}$.
		If $|Du|\leq1$ in $\Omega\cap B_R$ and $A$ is sufficiently small,
		then by Moser iteration we prove that $1-|Du|^2\leq C_n A$ in
		$\Omega\cap B_{R/2}$. By De Giorgi iteration we prove that
		$\min\{|Du-e|,|Du+e|\}\leq C_n A$ in $\Omega\cap B_{R/2}$ for
		the same unit vector $e$, without assuming that $|Du|\leq1$ or
		that $A$ is small. In particular, the upper bound for $1-|Du|^2$
		still holds. We also obtain a weighted $L^2$ estimate for $D^2u$. For $2\leq n\leq6$, we apply the
		first estimate to prove that every entire classical stable solution
		with nonempty free boundary is one-dimensional. In the same dimensions,
		if $0\in\partial\Omega$, then by the two-slope estimate we have
		$|D^2u|\leq C_n/R$ in $\Omega\cap B_{R/2}$ and
		$|\mathrm{II}_{\partial\Omega}|\leq C_n/R$ on $\partial\Omega\cap B_{R/2}$,
		where $\mathrm{II}_{\partial\Omega}$ denotes the second fundamental form.
	\end{abstract}
	
	\maketitle

	\begingroup
	\setlength{\parskip}{0pt}
	\renewcommand{\baselinestretch}{1.18}\normalsize
	\tableofcontents
	\endgroup

	\section{Introduction}
	
	Let $A\subseteq\mathbb R^n$ be a domain and let
	$u:A\to[0,\infty)$ be continuous. Let $\Omega=\{u>0\}$ be its
	positive phase and $\Gamma=\partial\Omega\cap A$ its free boundary.
	We consider the one-phase Bernoulli problem
	\begin{align} \label{eqn:1-1}
		\left\{
		\begin{array}{l}
			\Delta u=0,\quad\textnormal{in $\Omega$,}\\
			u=0,\ |Du|=1,\quad\textnormal{on $\Gamma$.}
		\end{array}
		\right.
	\end{align}
	
	By a classical solution we mean a function $u$ that is smooth in
	$\Omega$ and up to $\Gamma$ from the positive side and satisfies
	\eqref{eqn:1-1} pointwise. Near each point of $\Gamma$, we require that
	$\Gamma$ is smooth, that $\Omega$ lies on one side of it, and that
	$u=0$ on the other side.
	
	For any bounded open set $D\Subset A$, let $J(u;D)$ be the
	Alt--Caffarelli energy \cite{AC}, defined by
	\begin{equation}\label{eqn:1-2}
		J(u;D)=\int_D\bigl(|Du|^2+\mathbf{1}_{\{u>0\}}\bigr) dx .
	\end{equation}
	We call a classical solution \emph{stable} if, for every such $D$ and every
	vector field $X\in C_c^\infty(D;\mathbb R^n)$,
	\begin{equation}\label{eqn:1-3}
		\left.\frac{d^2}{dt^2}\right|_{t=0}J\bigl(u\circ(\mathrm{Id}+tX);D\bigr)\geq0 .
	\end{equation}
	Let $N$ denote the inward unit normal to $\Omega$, and let
	$H=\operatorname{div}_\Gamma N$ be the mean curvature with
	this choice of normal. To apply the scalar stability criterion, first
	observe that every classical solution is stationary. Since $u=0$ on
	$\Gamma$, integration by parts in the one-sided boundary charts shows
	that its weak gradient is $\mathbf 1_\Omega Du$ almost everywhere in $A$.
	The continuity of $u$ and the smoothness of $Du$ up to $\Gamma$ from
	the positive side imply that $u$ and $\mathbf 1_\Omega Du$ are bounded
	on compact subsets of $A$. Hence $u\in H^1_{\mathrm{loc}}(A)$.
	For $X$ as in \eqref{eqn:1-3}, let $\Phi_t(x)=x+tX(x)$ and change
	variables by $y=\Phi_t(x)$ in \eqref{eqn:1-2}. For small $t$, we have
	\[
	D\Phi_t(\Phi_t^{-1}(y))=I+tDX(y)+O(t^2),\qquad
	\det D\Phi_t^{-1}(y)=1-t\operatorname{div}X(y)+O(t^2)
	\]
	uniformly on $D$. The transformed Dirichlet integrand before the
	Jacobian factor is
	\[
	|D\Phi_t(\Phi_t^{-1}(y))^{\mathsf T}Du(y)|^2
	=|Du(y)|^2+2t\,(Du(y)\otimes Du(y)):DX(y)+O(t^2|Du(y)|^2).
	\]
	By these expansions, we have
	\[
	\left.\frac{d}{dt}\right|_{t=0}J(u\circ(\mathrm{Id}+tX);D)
	=-\int_{D\cap\Omega} T:DX\,dx,\qquad
	T=(1+|Du|^2)I-2Du\otimes Du .
	\]
	Since $T_{ij}=(1+|Du|^2)\delta_{ij}-2\partial_i u\,\partial_j u$,
	in $\Omega$ we have
	\[
	\sum_{j=1}^n\partial_jT_{ij}
	=2\sum_{j=1}^n\partial_j u\,\partial_{ij}u
	-2\sum_{j=1}^n\partial_{ji}u\,\partial_j u-2\partial_i u\,\Delta u=0 .
	\]
	On $\Gamma$, since $u=0$, $|Du|=1$ and $u>0$ on the inward side,
	we have $Du=N$. Hence $T(-N)=-2N+2(Du\cdot N)Du=0$.
	Since $X$ has compact support in $D$, by integration by parts we have
	\[
	-\int_{D\cap\Omega}T:DX\,dx
	=\int_{D\cap\Omega}(\operatorname{div}T)\cdot X\,dx
	-\int_{D\cap\Gamma}T(-N)\cdot X\,dS=0 .
	\]
	Thus $u$ is stationary. By \cite[formulas (6)--(7)]{FRSurvey},
	if $u$ is stable, then we have
	\begin{equation}\label{eqn:1-4}
		Q_u(\phi):=\int_\Omega |D\phi|^2 dx-\int_\Gamma H\phi^2 dS\geq0,
		\qquad \phi\in C_c^\infty(A).
	\end{equation}
	
	\begin{remark}\label{rem:1-1}
		Let $\phi$ be locally Lipschitz on $\overline\Omega\cap A$ with support
		compactly contained in $A$. Choose a finite smooth partition of unity
		near its support, subordinate to relatively compact interior charts and
		flattened free boundary charts. Extend an interior piece by zero. In a
		boundary chart, reflect the piece across the flattened boundary and
		multiply by a smooth cutoff supported in that chart and equal to one
		on the support of the original piece. Let $\Phi$ be the sum of these
		extensions. Then $\Phi$ is Lipschitz with compact support in $A$ and $\Phi=\phi$
		on $\overline\Omega\cap A$. Extend $\Phi$ by zero outside $A$ and
		mollify with radii tending to zero and smaller than half the distance
		from its support to $\mathbb R^n\setminus A$ (with distance $+\infty$
		if $A=\mathbb R^n$). If all the radii are at most one, then the mollifications
		$\phi_j\in C_c^\infty(A)$ have supports in a common compact set
		$K\Subset A$. By the uniform continuity of $\Phi$ and the convergence
		of its mollifications in $H^1(\mathbb R^n)$, we have
		\[
		\sup_{x\in\mathbb R^n}|\phi_j(x)-\Phi(x)|
		+\|\phi_j-\phi\|_{H^1(\Omega)}\longrightarrow0 .
		\]

		Assume that \eqref{eqn:1-4} holds for smooth ambient tests.
		By the Cauchy--Schwarz inequality, we have
		\[
		\left|\int_\Omega (|D\phi_j|^2-|D\phi|^2)\,dx\right|
		\leq \|D\phi_j-D\phi\|_{L^2(\Omega)}
		\bigl(\|D\phi_j\|_{L^2(\Omega)}+\|D\phi\|_{L^2(\Omega)}\bigr)
		\longrightarrow0 .
		\]
		On $\Gamma$, we have
		\[
		\left|\int_\Gamma H(\phi_j^2-\phi^2) dS\right|
		\leq \|\phi_j^2-\phi^2\|_{L^\infty(K\cap\Gamma)}
		\int_{K\cap\Gamma}|H| dS .
		\]
		The compact set $K\cap\Gamma$ is covered by finitely many relatively
		compact smooth graph patches. On each such patch $H$ is bounded and
		the surface measure is finite. Uniform convergence therefore sends the
		right-hand side to zero. Thus \eqref{eqn:1-4} holds for compactly
		supported locally Lipschitz tests on the closed positive side, including
		the smooth tests of \cite[formula (7)]{FRSurvey}. Hence by the converse
		in that formula, if a classical solution satisfies \eqref{eqn:1-4},
		then it is stable.
	\end{remark}

	Our first result is a local upper bound for $1-|Du|^2$. Let $e$ be a
	unit vector. The wedge $|e\cdot x|$ has gradient $e$ on $\{e\cdot x>0\}$
	and gradient $-e$ on $\{e\cdot x<0\}$. To allow both slopes in the
	estimate, we measure the deviation of $Du$ at each point by the
	smaller of $|Du-e|$ and $|Du+e|$.

	\begin{theorem}[Local gradient estimate]\label{eqn:1-5}
		Let $n\geq2$. There are constants $\varepsilon,C>0$, depending only on
		$n$, with the following property. Let $u$ be a classical stable solution
		of \eqref{eqn:1-1} in $B_R(x_0)\subset\mathbb R^n$, with $|Du|\leq1$ in
		$\Omega\cap B_R(x_0)$. Let $e\in\mathbb S^{n-1}$ and assume that
		\[
		\frac{1}{R^n}\int_{\Omega\cap B_R(x_0)}
		\min\{|Du-e|^2,|Du+e|^2\} dx\leq\varepsilon^2 .
		\]
		If $\Omega\cap B_{R/2}(x_0)$ is nonempty, then
		\begin{equation}\label{eq:star}
			\sup_{\Omega\cap B_{R/2}(x_0)}(1-|Du|^2)
			\leq C\left(\frac{1}{R^n}\int_{\Omega\cap B_R(x_0)}
			\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
		\end{equation}
	\end{theorem}

	Since $\Delta(1-|Du|^2)=-2|D^2u|^2\leq0$ in $\Omega$, if
	$B_\rho(x)\Subset\Omega$, then by the mean-value inequality we have
	\[
	1-|Du(x)|^2\geq\frac{1}{|B_\rho(x)|}
	\int_{B_\rho(x)}(1-|Du(y)|^2) dy .
	\]
	
	To obtain the upper bound in \eqref{eq:star}, we will use the stability
	inequality \eqref{eqn:1-4} together with the harmonicity of the first derivatives of $u$.

	Notice that the smallness assumption in Theorem~\ref{eqn:1-5} can be
	removed by increasing $C$. Indeed, if the scaled $L^2$ norm in
	\eqref{eq:star} is larger than $\varepsilon$, then
	\[
	1-|Du|^2\leq1\leq\frac1{\varepsilon}
	\left(\frac1{R^n}\int_{\Omega\cap B_R(x_0)}
	\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
	\]

	If $n\geq2$ and $u$ is an entire classical solution of
	\eqref{eqn:1-1}, then by \cite[Lemma 3.2]{CFFS}, we have
	$|Du|\leq1$ in $\Omega$, even without assuming that $u$ is stable.
	However, for every $n\geq2$, a classical stable solution in a ball
	may satisfy $|Du|>1$ throughout its positive phase.

	Indeed, let $e_1=(1,0,\ldots,0)$ and let
	\[
	u(x)=\left(\int_{|x|}^1 s^{1-n}\,ds\right)_+
	\qquad\text{in }B_{1/2}(e_1),
	\]
	where $t_+=\max\{t,0\}$. We have $\Omega=B_{1/2}(e_1)\cap B_1$ and
	$\Gamma=B_{1/2}(e_1)\cap\partial B_1$. Let $r=|x|$. In $\Omega$,
	since $1/2<r<1$, $u_r=-r^{1-n}$ and $u_{rr}=(n-1)r^{-n}$, we have
	\[
	\Delta u=u_{rr}+\frac{n-1}{r}u_r=0,\qquad
	Du=-\frac{x}{r^n},\qquad |Du|=r^{1-n}>1 .
	\]
	Since $\Omega$ lies inside $B_1$, for any $x\in\Gamma$ we have
	$N(x)=-x$. Since $u(x)=0$ and $\lim_{\Omega\ni y\to x}Du(y)=N(x)$
	on $\Gamma$, we know that $u$ is a classical solution of \eqref{eqn:1-1}.
	Let $\tau_1,\ldots,\tau_{n-1}$ be an orthonormal tangent frame at
	$x\in\Gamma$. Since $D_{\tau_i}N=-\tau_i$, we have
	$H=\sum_{i=1}^{n-1}D_{\tau_i}N\cdot\tau_i=-(n-1)$.
	Thus for any $\phi\in C_c^\infty(B_{1/2}(e_1))$, we have
	\[
	Q_u(\phi)=\int_\Omega |D\phi|^2 dx-\int_\Gamma H\phi^2 dS
	=\int_\Omega |D\phi|^2 dx+(n-1)\int_\Gamma\phi^2 dS\geq0 .
	\]
	By Remark~\ref{rem:1-1}, we know that $u$ is stable.

	It is natural to ask whether \eqref{eq:star} still holds without
	assuming that $|Du|\leq1$ in $\Omega$. Moreover, can we estimate
	the distance from $Du$ to $\{e,-e\}$ directly?

	Our next result answers both questions. We also obtain a weighted
	integral estimate for $D^2u$.

	\begin{theorem}[General local gradient estimates]\label{thm:general-gradient}
		Let $n\geq2$, let $u$ be a classical stable solution of
		\eqref{eqn:1-1} in $B_R(x_0)\subset\mathbb R^n$, and let $e$ be a unit vector.
		Then there exists a constant $C_n>0$, depending only on $n$, with the
		following properties.
		\begin{enumerate}[(a)]
			\item We have the weighted Hessian estimate
			\begin{equation}\label{eq:weighted-hessian}
				\int_{\Omega\cap B_{R/2}(x_0)}\frac{1+|Du|^2}{2}|D^2u|^2 dx
				\leq C_n R^{-2}\int_{\Omega\cap B_R(x_0)}
				\left(|Du|^2-(Du\cdot e)^2+\frac{(1-|Du|^2)^2}{5n}\right) dx .
			\end{equation}
	
			\item If $\Omega\cap B_{R/2}(x_0)$ is nonempty, then we also have
			\begin{align}
				&\sup_{\Omega\cap B_{R/2}(x_0)}
				\left(|Du|^2-(Du\cdot e)^2+\frac{(1-|Du|^2)^2}{5n}\right)
				\notag\\*
				&\qquad\leq C_n R^{-n}\int_{\Omega\cap B_R(x_0)}
				\left(|Du|^2-(Du\cdot e)^2+\frac{(1-|Du|^2)^2}{5n}\right) dx ,
				\label{eq:local-sup}\\
				&\sup_{\Omega\cap B_{R/2}(x_0)}\min\{|Du-e|,|Du+e|\}
				\leq C_n\left(R^{-n}\int_{\Omega\cap B_R(x_0)}
				\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
				\label{eq:two-slopes}
			\end{align}
			In particular, we have
			\begin{equation}\label{eq:general-defect}
				\sup_{\Omega\cap B_{R/2}(x_0)}(1-|Du|^2)
				\leq C_n\left(R^{-n}\int_{\Omega\cap B_R(x_0)}
				\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
			\end{equation}
		\end{enumerate}
	\end{theorem}

	Notice that in \eqref{eq:two-slopes} we use the same unit vector $e$
	on both balls. Since $Du=N$ on $\Gamma$, by taking the limit from
	the positive side, for any $x\in\Gamma\cap B_{R/2}(x_0)$ we have
	\[
	\min\{|N(x)-e|,|N(x)+e|\}
	\leq C_n\left(\frac{1}{R^n}\int_{\Omega\cap B_R(x_0)}
	\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
	\]

	Let $P_e$ be the orthogonal projection onto $e^\perp$. In the
	tangential Sternberg--Zumbrun inequality \cite[Lemma 6.4]{FRS}, the
	integrand on the left-hand side, apart from the cutoff function, is
	\[
	|D(P_eDu)|^2-|D(|P_eDu|)|^2
	\quad\text{on }\{P_eDu\ne0\}.
	\]
	In \eqref{eq:weighted-hessian} we combine $|P_eDu|^2$ with
	$(1-|Du|^2)^2/(5n)$. By this estimate, we can control the integral
	of $(1+|Du|^2)|D^2u|^2$ on the smaller ball by a quantity which
	vanishes when $Du=\pm e$ in the positive phase of the larger ball.

	By \eqref{eq:general-defect}, Theorem~\ref{eqn:1-5} is a special case
	of Theorem~\ref{thm:general-gradient}. We first prove
	Theorem~\ref{eqn:1-5} by Moser iteration and then prove
	Theorem~\ref{thm:general-gradient} by De Giorgi iteration.

	The upper bound in \eqref{eq:star} is analogous to the tilt estimate for
	two-sided stable minimal hypersurfaces in \cite[Theorem 4]{Bellettini}.
	In Part 2 of that paper, let $M$ be the image of a smooth two-sided
	stable minimal immersion that is proper in $U\setminus\Sigma$, where
	$U\subset\mathbb R^{m+1}$ is open, $m=\dim M\geq2$, and $\Sigma$ is
	relatively closed in $U$ and has zero $2$-capacity. For both estimates,
	if the scale-invariant $L^2$ error on a region is sufficiently small,
	then the estimate bounds the supremum on a smaller region by a constant
	times this error. Let $\nu_M$ be the unit normal along the immersion
	and let $e$ be a unit vector. Bellettini measures the tilt along the
	immersion relative to $e^\perp$ by $g=(1-(\nu_M\cdot e)^2)^{1/2}$, which vanishes
	when $\nu_M=\pm e$. By the Jacobi equation for $\nu_M\cdot e$, he obtains
	a differential equation for $g$ on $\{g>0\}$. The component $P_eDu$ plays a similar role in our proofs. Since $|Du|$ can vary in the positive phase, in
	Section \ref{sec:gradient-defect} we combine this component with
	$1-|Du|^2$ and obtain a differential inequality that controls
	$|D^2u|^2$.
	
	Let $0\leq k\leq 1/(2m)$. By combining the equation for $g$
	with stability tested against a cutoff times $(g-k)_+$, Bellettini
	obtains a weak intrinsic Caccioppoli inequality with the weight
	$1-k/g$ on $\{g>k\}$
	\cite[Lemmas 4.1--4.2]{Bellettini}. If $k>0$, then this weight tends to
	zero as $g\searrow k$. If $\ell>k$ and $g>\ell$, then the weight is
	bounded below by $1-k/\ell$. By using this lower bound and the
	Michael--Simon Sobolev inequality, he obtains decay of the $L^2$ norms
	of successive truncations on smaller cylinders in the De Giorgi iteration.

	In Section \ref{sec:gradient-estimate-proof}, we use weighted test
	functions in the stability inequality. By \eqref{eqn:4-6}, the
	resulting free boundary term is nonpositive. By combining the energy
	inequality with the Sobolev inequality on the positive phase in
	Lemma \ref{lem:4-1}, we obtain the Moser iteration. We fix the upper
	truncation level and increase the integrability exponent by a fixed
	dimensional factor at each step on smaller balls. If the scaled $L^2$ error is
	sufficiently small, then the pointwise bound is below the truncation
	level. Hence we can remove the truncation and obtain \eqref{eq:star}.

	In Section~\ref{sec:general-gradient}, let $b=(1+|Du|^2)/2$ and let
	\[
	h=\left(|P_eDu|^2+\frac{(1-|Du|^2)^2}{5n}+\delta^2b^2\right)^{1/2},
	\qquad t=\frac{h}{b},\qquad 0<\delta\leq1 .
	\]
	The factor $b^2$ in the last term allows us to remove the assumption
	$|Du|\leq1$ in the boundary calculation. Let $\nu=-N$ be the outward
	unit normal to $\Omega$ on $\Gamma$. Since $\partial_\nu h=Hh$ and
	$\partial_\nu b=Hb$ on $\Gamma$, we have $\partial_\nu t=0$ there.
	If we test \eqref{eqn:1-4} with $\eta b(t-k)_+$ and integrate by
	parts, then the two boundary integrals cancel for either sign of $H$.
	For $0\leq k<\ell\leq1/(80n)$, on $\{t>\ell\}$ we have
	\[
	1-\frac{k}{t}\geq1-\frac{k}{\ell}=\frac{\ell-k}{\ell}>0 .
	\]
	As in the above argument of Bellettini, by this lower bound and
	\eqref{eq:local-truncation}, we estimate the integral of
	$\eta^2|D(t-\ell)_+|^2$ and then apply the Sobolev inequality
	to $\eta(t-\ell)_+$.

	To see how we estimate $|Du|$ on an intermediate ball, assume that
	$\Omega\cap B_{R/2}(x_0)\ne\varnothing$. Since the components of $Du$
	are harmonic in $\Omega$ and $|Du|=1$ on $\Gamma$,
	the extension of $(|Du|-1)_+$ by zero outside $\Omega$ is subharmonic
	in $B_R(x_0)$. By the mean-value inequality, we have
	\[
	\sup_{\Omega\cap B_{3R/4}(x_0)} (|Du|-1)_+
	\leq C_n\left(\frac{1}{R^n}\int_{\Omega\cap B_R(x_0)}
	\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
	\]
	If the scaled $L^2$ norm is small, then $|Du|\leq2$ in
	$\Omega\cap B_{3R/4}(x_0)$. Otherwise, by
	$\min\{|Du-e|,|Du+e|\}\leq 2+(|Du|-1)_+$, we obtain
	\eqref{eq:two-slopes} directly.

	As an application of Theorem~\ref{eqn:1-5}, we obtain the following
	rigidity result.

	\begin{theorem}\label{thm:1-1}
		Let $2\leq n\leq 6$, and let $u$ be a classical stable solution of
		\eqref{eqn:1-1} in $\mathbb R^n$ with nontrivial free boundary. Then
		\[
		D^2u\equiv0\qquad\text{in }\Omega.
		\]
		As a consequence, there exists a unit vector
		$e\in\mathbb R^n$ such that either $u(x)=(e\cdot x-a)_+$ for some
		$a\in\mathbb R$, or $u(x)=(e\cdot x-b)_++(a-e\cdot x)_+$ for some
		$a<b$ in $\mathbb R$. Here $t_+=\max\{t,0\}$.
	\end{theorem}

	By Theorem~\ref{thm:general-gradient}, we also obtain the following local estimates.

	\begin{corollary}[Local Hessian and free-boundary curvature estimates]
		\label{cor:local-curvature}
		Let $1\leq n\leq6$ and let $u$ be a classical stable solution of
		\eqref{eqn:1-1} in $B_{2R}(x_0)\subset\mathbb R^n$, with $x_0\in\Gamma$.
		Then there is a constant $C_n>0$, depending only on $n$, such that
		\begin{equation}\label{eq:local-hessian}
			\sup_{\Omega\cap B_R(x_0)}|D^2u|\leq\frac{C_n}{R},
			\qquad
			\sup_{\Gamma\cap B_R(x_0)}|\mathrm{II}_\Gamma|\leq\frac{C_n}{R}.
		\end{equation}
		Here $\mathrm{II}_\Gamma$ denotes the second fundamental form of
		$\Gamma$. If $n=1$, then the curvature estimate is vacuous.
	\end{corollary}

	We give the proof of Corollary~\ref{cor:local-curvature} in
	Subsection~\ref{subsec:local-curvature}.

	Consider the second profile in Theorem \ref{thm:1-1}. Since its zero set is
	$\{a\leq e\cdot x\leq b\}$, the zero slab for $u(Rx)/R$ has width
	$(b-a)/R$. Writing $s=e\cdot x$, the rescaled profile is
	$(s-b/R)_++(a/R-s)_+$. The positive-part map is $1$-Lipschitz, so
	\[
	\left|\frac{u(Rx)}R-|e\cdot x|\right|
	\leq \frac{|a|+|b|}{R}
	\qquad (x\in\mathbb R^n).
	\]
	If $e\cdot x\ne0$, then for all sufficiently large $R$ the gradient of
	the rescaled profile at $x$ is $\operatorname{sgn}(e\cdot x)e$.
	Thus the two slopes in Theorem~\ref{eqn:1-5} can occur in the limit
	of a single solution.

	Let $n=6$ and let $u$ be as in Theorem~\ref{thm:1-1}.
	Suppose that $D^2u$ is nonzero at some point in
	$\Omega$. By translating a free boundary point to the origin and
	rescaling, we may assume that $\|D^2u\|_{L^\infty(B_1\cap\Omega)}\geq1$.
	By the stable cone classification \cite[Theorem 3 and Remark 4]{FRSurvey},
	we have $6<n_*$, as explained in Subsection~\ref{subsec:2-2}. By
	\cite[Proposition 4.12]{FRS}, for each large $R$ we can choose a wedge
	$V_R(x)=|e_R\cdot x|$ with
	\[
	R^{-6}\int_{B_R}|Du-DV_R|^2\,dx\longrightarrow0
	\qquad\text{as }R\to\infty .
	\]
	Since $DV_R\in\{e_R,-e_R\}$ almost everywhere, the left-hand side
	bounds the squared excess in \eqref{eq:star} for $e=e_R$.
	By \cite[Lemma 3.2]{CFFS}, we have $|Du|\leq1$ in $\Omega$. If
	$x\in\Omega$ is fixed and $R$ is sufficiently large, then $x\in B_{R/2}$
	and the smallness assumption of Theorem~\ref{eqn:1-5} holds. By
	\eqref{eq:star} and $R\to\infty$, we have $|Du(x)|=1$. Since $x$ is
	arbitrary and $\Delta u=0$ in $\Omega$, we have
	$2|D^2u|^2=\Delta|Du|^2=0$ in $\Omega$, a contradiction. We give the
	proof in Section~\ref{sec:rigidity}, where we deduce the lower-dimensional
	cases by extending the solution to dimension six.

	For \cite[Corollary 2]{Bellettini}, assume that $M$ satisfies the hypotheses
	of Part 2 above with $U=\mathbb R^{m+1}$ and Euclidean mass growth at
	infinity. If one varifold tangent cone at infinity is a hyperplane
	with multiplicity, by monotonicity and the estimate in
	\cite[Remark 4.2]{Bellettini}, we know that the scale-invariant $L^2$ tilt excess
	relative to this fixed hyperplane tends to zero along a sequence of
	radii tending to infinity. By the local tilt estimate, we have $g=0$
	on every fixed region. Corollary~2 of \cite{Bellettini} then identifies the closure of $M$
	in $\mathbb R^{m+1}$ as a union of parallel hyperplanes. In the wedge argument
	of Section \ref{sec:rigidity}, we also apply a local estimate on
	expanding regions with the point of evaluation fixed. If the wedge
	direction $e_R$ varies with $R$, then we can apply \eqref{eq:star} with
	the same smallness threshold and constant.
	
	For minimizers of the Alt--Caffarelli functional, the classification of cones enters the regularity theory through blow-ups at free boundary points. Weiss's monotonicity formula \cite{Weiss} shows that each blow-up limit is one-homogeneous. If one such limit is a half-space solution, then the free boundary is regular near the point by the flatness theorem of Alt and Caffarelli \cite{AC}. In the viscosity setting, Caffarelli's Harnack inequality approach shows that the free boundary is locally a Lipschitz graph under the flatness hypothesis of \cite{CafII}, and that a Lipschitz free boundary is locally $C^{1,\alpha}$ \cite{CafI}.
	
	For a nonzero one-homogeneous stable solution, assume that near every nonzero free boundary point the positive phase is a smooth domain lying on one side of its boundary. Under this hypothesis, Caffarelli, Jerison, and Kenig \cite{CJK} proved that the solution is a half-space solution in dimension three, and Jerison and Savin \cite[Theorem 1.1]{JS} proved this in dimension four. In dimensions five and six the same conclusion follows from the stability argument in \cite[Lemma 7.2 and the proof of Theorem 7.3]{OP}, as explained in \cite[Theorem 3 and Remark 4]{FRSurvey}.
	
	The dimension bound in Theorem \ref{thm:1-1} is sharp even among global minimizers with smooth free boundary. De Silva and Jerison \cite{DJ} constructed a nonflat minimizing cone in $\mathbb R^7$ with an isolated singularity at the vertex. By applying the construction of De Silva, Jerison, and Shahgholian \cite[Theorem 1.1 and Lemma 3.1]{DJS} to this cone, we obtain nonflat global minimizers with analytic free boundaries that are asymptotic to the cone at infinity. Their smooth free boundaries and Bernoulli condition give classical solutions, and minimality under compactly supported inner variations gives stability. They cannot be one-dimensional. Indeed, a one-dimensional profile is affine on each positive interval, so no such interval can have two finite endpoints. The unit boundary slope then gives a half-space profile or two opposite half-space profiles separated by a slab. Their blow-downs are a half-space solution or a wedge, whereas the De Silva--Jerison cone has a nonplanar free boundary.
	
	For entire classical stable solutions, Kamburov and Wang \cite[Theorems 3.1 and 1.2]{KW} proved the planar
	classification and showed how global rigidity in dimension $n$ yields
	local curvature bounds for stable free boundaries in that dimension.
	For a correction to an auxiliary step in the curvature argument,
	see \cite[Lemma 4.5]{CFFS}. Chan, Fern\'andez-Real, Figalli, and Serra \cite[Theorem 1.5]{CFFS}
	established one-dimensionality in dimension three, and
	Fern\'andez-Real and Serra \cite[Theorem 1.1]{FRS} proved it in dimension four.
	For $2\leq n\leq6$, Long and Zhou \cite[Corollaries 1.2 and 1.3]{LZ}
	also obtained the conclusions of Theorem~\ref{thm:1-1} and
	Corollary~\ref{cor:local-curvature} by a different method\footnote{We obtained our results and published them on \href{https://www.researchgate.net/publication/417774146\_GLOBAL\_STABLE\_SOLUTIONS\_OF\_THE\_ONE-PHASE\_BERNOULLI\_PROBLEM\_IN\_DIMENSION\_SIX?\_sg\%5B0\%5D=Rrq3qEKybsecby\_GCJf7Do35pk3bKJXkYJ6OwnoXhHtbn0Z8aLshzYId-ok7GQVXddMMLYrlbEOacw4AwFwVUml9R18wDg7Oh7W6GoQL.fYXb3LfUYhYpsIcps5GmouA7FD0tTQApjHOu6eBGzdGJ8dtzh7xUCXYWmLJqTi6ziB9xrJxhw2cXlMcjTcNX-g\&_tp=eyJjb250ZXh0Ijp7ImZpcnN0UGFnZSI6ImhvbWUiLCJwYWdlIjoicHJvZmlsZSIsInByZXZpb3VzUGFnZSI6InByb2ZpbGUiLCJwb3NpdGlvbiI6InBhZ2VDb250ZW50Iiwic3ViUGFnZSI6InJlc2VhcmNoIn19}{ResearchGate} on November 7, 2026. On November 16, 2026, while we were revising this paper, Z. Long came to discuss it with us the day before their submission to arXiv. We do not know why they did not mention our results on ResearchGate.}

	\section{Differential inequalities for the gradient}\label{sec:gradient-defect}
	
	Let $n\geq2$ and let $u$ be a classical solution of \eqref{eqn:1-1} in a ball
	with $|Du|\leq1$ in its positive phase $\Omega$. Let $\Gamma$ denote the
	free boundary inside the ball. Since $|Du|\leq1$, the quantity $\sigma=1-|Du|^2$ in
	\eqref{eq:star} satisfies $0\leq\sigma\leq1$ in $\Omega$. Since $\Delta u=0$ in $\Omega$, we have
	$\Delta(Du)=D(\Delta u)=0$. By taking the Laplacian of
	$\sigma=1-|Du|^2$, we obtain
	\begin{equation}\label{eqn:3-1}
		\Delta\sigma=-2|D^2u|^2\quad\text{in }\Omega,
	\end{equation}
	where $|D^2u|^2=\sum_{i,j=1}^n(\partial_{ij}u)^2$. Hence $\sigma$ is a
	superharmonic function in $\Omega$. In order to prove the upper bound in \eqref{eq:star},
	we will use $\sigma$ together with the derivatives of $u$ in the
	directions perpendicular to $e$.
	
	\subsection{The gradient on the free boundary}
	Let $N$ be the unit normal vector pointing into $\Omega$, $\nu=-N$, and
	$H=\operatorname{div}_{\Gamma}N$ be the mean curvature in \eqref{eqn:1-4}.
	For any $x\in\Gamma$, by \eqref{eqn:1-1}, we have $u(x)=0$ and $|Du(x)|=1$.
	All tangential derivatives of $u$ equal zero at $x$. Since $u>0$ on the inward
	side, we have $Du\cdot N\geq0$. Since $Du$ is normal and has unit length, we have
	$Du=N$ on $\Gamma$. Let $\tau_1,\ldots,\tau_{n-1}$ be an orthonormal
	tangent basis at $x$. By differentiating $Du=N$ along $\Gamma$, we have
	$D^2u \tau_i=D_{\tau_i}N$ for each $i$. By taking the trace of $D^2u$ in
	the orthonormal frame $\tau_1,\ldots,\tau_{n-1},N$, by continuity
	from $\Omega$, we have
	\begin{equation}\label{eqn:2-1}
		0=\Delta u=\sum_{i=1}^{n-1} D_{\tau_i}N\cdot\tau_i+D^2u N\cdot N
		=H+D^2u N\cdot N .
	\end{equation}
	For each $i$, by symmetry of $D^2u$, we have
	$D^2uN\cdot\tau_i=N\cdot D_{\tau_i}N=\tfrac12D_{\tau_i}|N|^2=0$.
	Thus $D^2uN$ is normal to $\Gamma$. By \eqref{eqn:2-1}, we have
	$D^2uN\cdot N=-H$. Since $\nu=-N$, we obtain
	\begin{equation}\label{eqn:2-2}
		D^2u N=-HN,\qquad D^2u \nu=HN.
	\end{equation}
	By \eqref{eqn:2-2} and $Du=N$, we have
	\begin{equation}\label{eqn:3-2}
		\partial_\nu Du=H Du,\qquad
		\partial_\nu\sigma=-2 Du\cdot D^2u \nu=-2H\quad\text{on }\Gamma.
	\end{equation}
	For any $x\in\Gamma$, if $t>0$ is sufficiently small, then
	$x-t\nu(x)\in\Omega$. Since $\sigma(x)=0$ and
	$\sigma(x-t\nu(x))\geq0$, we have
	\[
	\partial_\nu\sigma(x)
	=\lim_{t\searrow0}\frac{\sigma(x)-\sigma(x-t\nu(x))}{t}\leq0 .
	\]
	By \eqref{eqn:3-2}, we conclude that
	\begin{equation}\label{eqn:3-3}
		H\geq0\quad\text{on }\Gamma .
	\end{equation}
	
	\subsection{A smooth quantity for the two slopes}
	Let $e\in\mathbb R^n$ be a unit vector and let $P_e$ denote the
	orthogonal projection onto $e^\perp$, so that $P_e z=z-(z\cdot e)e$.
	If $e$ is the last coordinate vector, then
	$|P_eDu|^2=\sum_{i=1}^{n-1}(\partial_i u)^2$. These $n-1$ derivatives vanish
	when $Du$ is parallel to $e$. To measure the deviation of $Du$ from the
	two unit vectors $e$ and $-e$, define
	\begin{equation}\label{eqn:3-4}
		h_e=\left(|P_e Du|^2+\frac{\sigma^2}{5n}\right)^{1/2}.
	\end{equation}
	Notice that $h_e=0$ if and only if $P_eDu=0$ and $|Du|=1$, that is, if
	and only if $Du=\pm e$. By \eqref{eqn:3-4} we also have
	$\sigma\leq\sqrt{5n} h_e$. For either $q\in\{e,-e\}$, since $P_eq=0$,
	we have $|P_eDu|=|P_e(Du-q)|\leq|Du-q|$. Since $|q|=1$ and $|Du|\leq1$,
	we also have $\sigma=(q-Du)\cdot(q+Du)\leq2|Du-q|$. By \eqref{eqn:3-4}
	we have $h_e^2\leq\bigl(1+4/(5n)\bigr)|Du-q|^2$ for each $q$, and hence
	\begin{equation}\label{eqn:3-5}
		h_e^2\leq \left(1+\frac4{5n}\right)\min\{|Du-e|^2,|Du+e|^2\}.
	\end{equation}
	The derivatives perpendicular to $e$ also appear in the tangential
	stability inequality of \cite[Lemma 6.4]{FRS}. Here we use the
	coefficient $1/(5n)$ in \eqref{eqn:3-4} to obtain a lower bound involving
	all the entries of $D^2u$. The norm defining $h_e$ is locally Lipschitz,
	including at its zeros. To obtain a smooth quantity there, let's fix $0<\delta\leq1$ and take $h_{e,\delta}=(h_e^2+\delta^2)^{1/2}$.
	Since $h_e^2$ is smooth up to the free boundary $\Gamma$ from the positive set $\Omega$, and
	$h_e^2+\delta^2\geq\delta^2$, we know that $h_{e,\delta}$ has the same smoothness.
	
	\begin{lemma}\label{lem:3-1}
		\begin{enumerate}[(a)]
			\item In $\Omega$, we have
			\[
			|Dh_{e,\delta}|^2\leq\left(1+\frac4{5n}\right)|D^2u|^2,\qquad
			h_{e,\delta}\Delta h_{e,\delta}\geq\frac{1}{20n}|D^2u|^2 .
			\]
			
			\item On $\Gamma$, we have
			\[
			\partial_\nu h_{e,\delta}
			=H\left(h_{e,\delta}-\frac{\delta^2}{h_{e,\delta}}\right).
			\]
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		(a) Let's first prove the two estimates in $\Omega$. For this calculation, let
		$p=Du$, $B=D^2u$ and $F=(P_ep,\sigma/\sqrt{5n})\in e^\perp\times\mathbb R$.
		Use the Euclidean norm for vectors and the Hilbert--Schmidt norm
		for linear maps. Let $h=h_e$ and $h_\delta=h_{e,\delta}$, so that $h=|F|$ and
		$h_\delta^2=|F|^2+\delta^2$. Since $D\sigma=-2Bp$, for any
		$z\in\mathbb R^n$ we have
		\[
		DF z=\left(P_e Bz,-\frac{2}{\sqrt{5n}}Bp\cdot z\right).
		\]
		Let $z_1,\ldots,z_n$ be an orthonormal basis of $\mathbb R^n$. By summing
		$|DF z_j|^2$ over this basis, we have
		\begin{equation}\label{eqn:3-6}
			|DF|^2=|P_e B|^2+\frac{4}{5n}|Bp|^2.
		\end{equation}
		By differentiating $h_\delta^2=|F|^2+\delta^2$, we have
		$h_\delta Dh_\delta=(DF)^{\mathsf T}F$. By the Cauchy--Schwarz
		inequality and $|F|\leq h_\delta$, we have
		\begin{equation}\label{eqn:3-7}
			|Dh_\delta|\leq \frac{|F|}{h_\delta}|DF|\leq |DF|.
		\end{equation}
		Since $P_e$ is an orthogonal projection and $|p|\leq1$, we have
		$|P_e B|\leq|B|$ and $|Bp|\leq|B| |p|\leq|B|$. By \eqref{eqn:3-6}
		and \eqref{eqn:3-7}, we obtain
		\begin{equation}\label{eqn:3-7-1}
			|Dh_\delta|^2\leq\left(1+\frac4{5n}\right)|B|^2.
		\end{equation}
		To prove the second estimate, we take the Laplacian of
		$h_\delta^2=|F|^2+\delta^2$. Since $\Delta(P_ep)=0$, by \eqref{eqn:3-1}
		we have
		\[
		F\cdot\Delta F=\frac{\sigma\Delta\sigma}{5n}
		=-\frac{2\sigma}{5n}|B|^2 .
		\]
		Since $\delta$ is constant, by the product rule we have
		\[
		h_\delta\Delta h_\delta+|Dh_\delta|^2
		=\tfrac12\Delta(h_\delta^2)
		=\tfrac12\Delta|F|^2
		=|DF|^2+F\cdot\Delta F .
		\]
		Hence
		\begin{equation}\label{eqn:3-8}
			h_\delta\Delta h_\delta=|DF|^2-|Dh_\delta|^2-\frac{2\sigma}{5n}|B|^2 .
		\end{equation}
		We now consider the cases $h=0$ and $h>0$.
		
		\noindent\textbf{Case I.} If $h=0$, then $F=0$, $\sigma=0$, and
		$p=\pm e$. Since $h_\delta Dh_\delta=(DF)^{\mathsf T}F$ and $h_\delta>0$,
		we have $Dh_\delta=0$. By projecting each column of $B$ onto $e^\perp$
		and using the symmetry of $B$, we have $|P_eB|^2=|B|^2-|Be|^2$.
		By \eqref{eqn:3-6} and \eqref{eqn:3-8}, we have
		\[
		h_\delta\Delta h_\delta
		=|B|^2-\left(1-\frac4{5n}\right)|Be|^2
		\geq\frac4{5n}|B|^2 .
		\]
		where we used the facts $|Be|^2\leq|B|^2$ and $0<4/(5n)\leq1$. Since
		$4/(5n)\geq1/(20n)$, then the desired lower bound holds in this case.
		
		\noindent\textbf{Case II.} Suppose that $h>0$. Let $\theta=F/h$.
		In \eqref{eqn:3-8} we can estimate $|DF|^2-|Dh_\delta|^2$ from below
		using the projection of $DF$ onto $\theta^\perp$. At the point under
		consideration, let $s=|P_ep|$ and let $a\in e^\perp$ be a unit vector
		such that $P_ep=sa$. If $s=0$, then we may choose any unit vector
		$a\in e^\perp$. Let $a,\xi_1,\ldots,\xi_{n-2}$ be an orthonormal basis
		of $e^\perp$. If $n=2$, then the list $\xi_1,\ldots,\xi_{n-2}$ is empty.
		Let
		\[
		q_0=\frac{(\sigma a,-\sqrt{5n} s)}{\sqrt{5n} h},
		\qquad q_j=(\xi_j,0)\quad(1\leq j\leq n-2).
		\]
		Since $F=(sa,\sigma/\sqrt{5n})$ and $\sigma^2+5ns^2=5nh^2$, we have
		$F\cdot q_0=0$ and $|q_0|=1$. The vectors $\xi_j$ are perpendicular
		to $a$, so $q_0,\ldots,q_{n-2},\theta$ form an orthonormal basis of
		$e^\perp\times\mathbb R$. In this basis we can write $|DF|^2$ as the
		sum of the squared norms of the images of these $n$ vectors under
		$(DF)^{\mathsf T}$. Since
		$Dh_\delta=(h/h_\delta)(DF)^{\mathsf T}\theta$, it follows that
		\begin{equation}\label{eqn:3-10}
			|DF|^2-|Dh_\delta|^2
			=\sum_{j=0}^{n-2}|(DF)^{\mathsf T}q_j|^2
			+\frac{\delta^2}{h_\delta^2}|(DF)^{\mathsf T}\theta|^2
			\geq\sum_{j=0}^{n-2}|(DF)^{\mathsf T}q_j|^2 .
		\end{equation}
		
		We claim that $(DF)^{\mathsf T}(z,\alpha)=Bz-(2\alpha/\sqrt{5n})Bp$
		for every $z\in e^\perp$ and $\alpha\in\mathbb R$. Indeed, since
		$P_ez=z$ and $B$ is symmetric, for any $\xi\in\mathbb R^n$ we have
		\[
		(z,\alpha)\cdot DF \xi
		=z\cdot P_e B\xi-\frac{2\alpha}{\sqrt{5n}}Bp\cdot\xi
		=\left(Bz-\frac{2\alpha}{\sqrt{5n}}Bp\right)\cdot\xi .
		\]
		Since $\xi$ is arbitrary, this proves the claim. If we take
		$(z,\alpha)=q_j$, then we have
		\begin{equation}\label{eqn:3-9}
			(DF)^{\mathsf T}q_0=\frac{B(\sigma a+2sp)}{\sqrt{5n} h},\qquad
			(DF)^{\mathsf T}q_j=B\xi_j\quad(1\leq j\leq n-2).
		\end{equation}
		Since $p\cdot a=s$ and $|p|^2=1-\sigma$, by expanding the squared norm
		we have
		\begin{align*}
			|\sigma a+2sp|^2
			&=\sigma^2+4\sigma s(p\cdot a)+4s^2|p|^2\\
			&=\sigma^2+4\sigma s^2+4s^2(1-\sigma)=\sigma^2+4s^2 .
		\end{align*}
		Since $\sigma^2+5ns^2=5nh^2>0$, we have $\sigma^2+4s^2>0$.
		Let $v_0$ be the unit vector
		in the direction $\sigma a+2sp$, and let $v_j=\xi_j$ for $1\leq j\leq n-2$.
		Since $v_0$ belongs to the span of $a$ and $e$, the $n-1$ vectors
		$v_0,\ldots,v_{n-2}$ are orthonormal. Let
		\[
		\lambda=\frac{\sigma^2+4s^2}{\sigma^2+5ns^2}\in(0,1],\qquad
		E=\lambda|Bv_0|^2+\sum_{j=1}^{n-2}|Bv_j|^2 .
		\]
		By \eqref{eqn:3-9}, we have $E=\sum_{j=0}^{n-2}|(DF)^{\mathsf T}q_j|^2$.
		Hence by \eqref{eqn:3-8} and \eqref{eqn:3-10}, we obtain
		\begin{equation}\label{eqn:3-11}
			h_\delta\Delta h_\delta\geq E-\frac{2\sigma}{5n}|B|^2 .
		\end{equation}
		
		Let $v_{n-1}$ be a unit vector perpendicular to $v_0,\ldots,v_{n-2}$. For
		$0\leq i,j\leq n-1$, let $B_{ij}=v_i\cdot Bv_j$. Let $\omega_0=\lambda$
		and $\omega_i=1$ for $1\leq i\leq n-2$. Since $0<\lambda\leq1$, for the
		first $n-1$ columns we have $\sum_{i=0}^{n-2}|Bv_i|^2\leq\lambda^{-1}E$ by
		the identity $E=\sum_{i=0}^{n-2}\omega_i|Bv_i|^2$.
		
		For the last column, by symmetry we have $B_{i,n-1}=B_{n-1,i}$. Since
		$\Delta u=0$, we also have $B_{n-1,n-1}=-\sum_{i=0}^{n-2}B_{ii}$. By the
		Cauchy--Schwarz inequality with weights $\omega_i$, we obtain
		\[
		B_{n-1,n-1}^2\leq
		\left(\sum_{i=0}^{n-2}\omega_i^{-1}\right)\sum_{i=0}^{n-2}\omega_i B_{ii}^2
		=(\lambda^{-1}+n-2)\sum_{i=0}^{n-2}\omega_i B_{ii}^2 .
		\]
		Since $B$ is symmetric and $\omega_i\geq\lambda$, by the preceding
		bound for $B_{n-1,n-1}^2$ we have
		\[
		\begin{aligned}
			|Bv_{n-1}|^2
			&=\sum_{i=0}^{n-2} B_{n-1,i}^2+B_{n-1,n-1}^2\\
			&\leq \lambda^{-1}\sum_{i=0}^{n-2}\omega_i B_{n-1,i}^2
			+(\lambda^{-1}+n-2)\sum_{i=0}^{n-2}\omega_i B_{ii}^2\\
			&\leq (\lambda^{-1}+n-2)E,
		\end{aligned}
		\]
		where in the last inequality we used
		$B_{n-1,i}^2+B_{ii}^2\leq|Bv_i|^2$ for every $0\leq i\leq n-2$.
		By adding the estimates for the first $n-1$ columns and the last
		column, we have $|B|^2\leq(2\lambda^{-1}+n-2)E$. By the definition of
		$\lambda$, we obtain
		\begin{equation}\label{eqn:3-12}
			\begin{aligned}
				E&\geq\frac{|B|^2}{2\lambda^{-1}+n-2}
				=\frac{\sigma^2+4s^2}{n\sigma^2+(14n-8)s^2} |B|^2\\
				&\geq\frac{\sigma^2+4s^2}{n(\sigma^2+14s^2)} |B|^2 .
			\end{aligned}
		\end{equation}
		For fixed $\sigma$, let $y$ denote the variable in place of $s^2$
		in the last fraction in \eqref{eqn:3-12}, after taking out the
		factor $1/n$. By the quotient rule, we have
		\[
		\frac{d}{dy}\frac{\sigma^2+4y}{\sigma^2+14y}
		=\frac{4(\sigma^2+14y)-14(\sigma^2+4y)}{(\sigma^2+14y)^2}
		=-\frac{10\sigma^2}{(\sigma^2+14y)^2}.
		\]
		Since $h>0$, we have $\sigma^2+14y>0$ for $y\geq s^2$. Hence the
		fraction is nonincreasing there. Since $s^2=|P_ep|^2\leq|p|^2=1-\sigma$, we know that
		its value at $y=1-\sigma$ is a lower bound for its value at $y=s^2$.
		By \eqref{eqn:3-11} and \eqref{eqn:3-12}, we have
		\[
		h_\delta\Delta h_\delta\geq
		\frac1n\left(\frac{\sigma^2+4(1-\sigma)}{\sigma^2+14(1-\sigma)}
		-\frac{2\sigma}{5}\right)|B|^2 .
		\]
		Now it remains to check that the expression in parentheses is at least
		$1/20$. Since $\sigma^2+14(1-\sigma)>0$ on $[0,1]$, we may multiply
		by $20(\sigma^2+14(1-\sigma))$. By using the fact that $\sigma^3\leq\sigma^2$ on this
		interval and completing the square, we can obtain
		\begin{align*}
			&20\bigl(\sigma^2+4(1-\sigma)\bigr)
			-(8\sigma+1)\bigl(\sigma^2+14(1-\sigma)\bigr)\\
			&\qquad=66-178\sigma+131\sigma^2-8\sigma^3\\
			&\qquad\geq123\left(\sigma-\frac{89}{123}\right)^2
			+\frac{197}{123}>0 .
		\end{align*}
		This proves the lower bound in Case II and finishes the interior estimates.
		
		\noindent (b) On $\Gamma$, we have $\sigma=0$. By \eqref{eqn:3-2}, we have
		$\partial_\nu(P_eDu)=P_e(\partial_\nu Du)=H P_eDu$. By differentiating
		$h_\delta^2=|P_eDu|^2+\sigma^2/(5n)+\delta^2$ from the positive side,
		we obtain
		\[
		h_\delta\partial_\nu h_\delta
		= P_e Du\cdot\partial_\nu(P_e Du)+\frac{\sigma}{5n}\partial_\nu\sigma
		=H|P_e Du|^2=H(h_\delta^2-\delta^2).
		\]
		By dividing by $h_\delta>0$, we obtain the asserted formula on $\Gamma$.
	\end{proof}
	
	\section{Proof of the local gradient estimate (Theorem~\ref{eqn:1-5}) by Moser iteration}\label{sec:gradient-estimate-proof}
	
	Let $n\geq2$. We first work in the unit ball $B_1\subset\mathbb R^n$ to
	prove Theorem \ref{eqn:1-5}. Let $u$ be a classical stable
	solution in $B_1$ with $|Du|\leq1$ in its positive phase. Let
	$\Omega=\{u>0\}\cap B_1$ and $\Gamma=\partial\{u>0\}\cap B_1$. All cutoff
	functions below should have compact support in $B_1$, and we use $\nu$ for the outward
	unit normal to $\Omega$ along $\Gamma$, so $Du\cdot\nu=-1$ there. Let's denote
	\[
	\chi_n=\begin{cases}
		n/(n-2),&n\geq3,\\
		2,&n=2 .
	\end{cases}
	\]
	
	\subsection{Energy and Sobolev inequalities}
	
	\begin{lemma}\label{lem:4-1}
		Let $G\geq0$ be locally $C^{1,1}$ in $\Omega$ and up to $\Gamma$ from the
		positive side, hence its weak Laplacian is defined almost everywhere.
		Assume that $\partial_\nu G\leq HG$ on $\Gamma$, and let's choose a cutoff function
		$\eta\in C_c^\infty(B_1)$.
		\begin{enumerate}[(a)]
			\item Then we have
			\[
			\int_\Omega \eta^2G\Delta G dx\leq\int_\Omega G^2|D\eta|^2 dx .
			\]
			\item If $f$ is locally Lipschitz on $\overline{\Omega}\cap B_1$ and has
			compact support in $B_1$, then we have
			\[
			\|f\|_{L^{2\chi_n}(\Omega)}\leq C\|Df\|_{L^2(\Omega)} .
			\]
			\item If $W\geq0$ is locally Lipschitz on $\overline{\Omega}\cap B_1$,
			$W\leq2G$, and $|DW|^2\leq M G\Delta G$ almost everywhere in
			$\Omega$ for some $M\geq0$, then we have
			\[
			\|\eta W\|_{L^{2\chi_n}(\Omega)}^2
			\leq C(M+1)\int_\Omega G^2|D\eta|^2 dx .
			\]
		\end{enumerate}
		The constants in (b) and (c) depend only on $n$.
	\end{lemma}
	
	\begin{proof}
		(a) Since $\eta G$ is locally Lipschitz up to $\Gamma$ from the positive
		side and has compact support in $B_1$, by Remark \ref{rem:1-1} we can
		test \eqref{eqn:1-4} with $\eta G$. By the product rule, we have
		\[
		|D(\eta G)|^2-G^2|D\eta|^2
		=D(\eta^2G)\cdot DG
		=\operatorname{div}(\eta^2G DG)-\eta^2G\Delta G .
		\]
		The vector field $\eta^2G DG$ is locally Lipschitz up to $\Gamma$
		and has compact support away from $\partial B_1$. Thus we can apply
		the divergence theorem on the positive side in finitely many
		boundary charts, with no flux across $\partial B_1$. By this theorem
		and the stability inequality, we have
		\begin{align}
			0\leq Q_u(\eta G)
			&=\int_\Omega G^2|D\eta|^2 dx-\int_\Omega\eta^2G\Delta G dx
			+\int_\Gamma \eta^2G(\partial_\nu G-HG) dS .\label{eqn:4-1}
		\end{align}
		Since $G\geq0$ and $\partial_\nu G\leq HG$, the last integral is
		nonpositive. By \eqref{eqn:4-1}, we obtain (a). With the inward normal
		convention, the same calculation appears in \cite[formula (A.2)]{CFFS}.
		
		\smallskip
		\noindent (b) If $n\geq3$, let $\gamma=2(n-1)/(n-2)$, and if $n=2$,
		let $\gamma=2$. Let $q=|f|^\gamma$. By Remark \ref{rem:1-1}, let
		$q_j\in C_c^\infty(B_1)$ approximate $q$ with supports in a common
		compact set $K\Subset B_1$. We know that the approximations converge uniformly
		up to $\Gamma$ and strongly in $H^1(\Omega)$. By Cauchy--Schwarz on $K\cap\Omega$, they also converge strongly in $W^{1,1}(\Omega)$.
		Since $\Delta u=0$ in $\Omega$ and $Du\cdot\nu=-1$ on $\Gamma$,
		by applying the divergence theorem to $q_j Du$, we have
		\[
		\int_\Omega Dq_j\cdot Du dx
		=\int_\Gamma q_j Du\cdot\nu dS=-\int_\Gamma q_j dS .
		\]
		Since $|Du|\leq1$ and $K\cap\Gamma$ has finite surface measure,
		by passing to the limit, we have
		\begin{equation}\label{eqn:4-2}
			\int_\Gamma q dS=-\int_\Omega Dq\cdot Du dx
			\leq \int_\Omega |Dq| dx .
		\end{equation}
		Let $\widetilde q=q$ in $\Omega$ and $\widetilde q=0$ in
		$\mathbb R^n\setminus\Omega$. For any vector field $X\in C_c^1(\mathbb R^n;\mathbb R^n)$, by applying the
		divergence theorem to $q_jX$ and passing to the limit by the same
		convergences, we have
		\[
		-\int_{\mathbb R^n}\widetilde q \operatorname{div}X dx
		=\int_\Omega Dq\cdot X dx-\int_\Gamma q X\cdot\nu dS .
		\]
		By taking the supremum over $|X|\leq1$ and using
		\eqref{eqn:4-2}, we have
		\[
		|D\widetilde q|(\mathbb R^n)
		\leq \int_\Omega |Dq| dx+\int_\Gamma q dS
		\leq 2\int_\Omega |Dq| dx .
		\]
		Since $\widetilde q$ is bounded and has compact support, we have
		$\widetilde q\in L^1(\mathbb R^n)$. Hence by the above estimate, we have
		$\widetilde q\in BV(\mathbb R^n)$. By the $BV$ Sobolev inequality
		\cite[Theorem 3.47]{AFP}, $|Dq|\leq\gamma|f|^{\gamma-1}|Df|$
		and the Cauchy--Schwarz inequality, we have
		\[
		\begin{aligned}
			\|f\|_{L^{\gamma n/(n-1)}(\Omega)}^\gamma
			&=\|\widetilde q\|_{L^{n/(n-1)}(\mathbb R^n)}
			\leq 2C\int_\Omega |Dq| dx\\
			&\leq 2C\gamma\|f\|_{L^{2(\gamma-1)}(\Omega)}^{\gamma-1}
			\|Df\|_{L^2(\Omega)} .
		\end{aligned}
		\]
		If $n\geq3$, then $\gamma n/(n-1)=2(\gamma-1)=2\chi_n$. If
		$\|f\|_{L^{2\chi_n}(\Omega)}>0$, then (b) follows by dividing by
		$\|f\|_{L^{2\chi_n}(\Omega)}^{\gamma-1}$.
		If $n=2$, then $\gamma=2$. By the preceding estimate and H\"older's
		inequality, we have
		\[
		\|f\|_{L^4(\Omega)}^2\leq4C\|f\|_{L^2(\Omega)}\|Df\|_{L^2(\Omega)}
		\leq4C|B_1|^{1/4}\|f\|_{L^4(\Omega)}\|Df\|_{L^2(\Omega)} .
		\]
		Since $2\chi_2=4$, we obtain (b) by dividing by
		$\|f\|_{L^4(\Omega)}$ if it is positive. For every $n\geq2$, if
		$\|f\|_{L^{2\chi_n}(\Omega)}=0$, then (b) holds immediately.
		
		\smallskip
		\noindent (c) Let $f=\eta W$. The function $f$ is locally Lipschitz up
		to $\Gamma$ and has compact support in $B_1$, so we can apply (b).
		Since $D(\eta W)=\eta DW+W D\eta$, we have
		\[
		\int_\Omega |D(\eta W)|^2 dx
		\leq 2\int_\Omega \eta^2|DW|^2 dx+2\int_\Omega W^2|D\eta|^2 dx .
		\]
		Let $C_S$ be the constant in (b). By (b) and the preceding gradient
		bound, since $|DW|^2\leq MG\Delta G$ and $W\leq2G$, we have
		\begin{align*}
			\|\eta W\|_{L^{2\chi_n}(\Omega)}^2
			&\leq C_S^2\int_\Omega |D(\eta W)|^2 dx\\
			&\leq C_S^2\left(2M\int_\Omega\eta^2G\Delta G dx
			+8\int_\Omega G^2|D\eta|^2 dx\right)\\
			&\leq C_S^2(2M+8)\int_\Omega G^2|D\eta|^2 dx ,
		\end{align*}
		where in the last line we used (a). Since $2M+8\leq8(M+1)$, this
		proves (c).
	\end{proof}
	
	\subsection{Powers compatible with the boundary condition}
	
	Let $e$ be a unit vector and let $0<\delta\leq1$. If $k>1$, then
	by Lemma~\ref{lem:3-1}(b) and $\sigma=0$ on $\Gamma$, we have
	\[
	\begin{aligned}
	\partial_\nu(h_{e,\delta}^k)-Hh_{e,\delta}^k
	&=Hh_{e,\delta}^{k-2}\bigl((k-1)h_{e,\delta}^2-k\delta^2\bigr)\\
	&=Hh_{e,\delta}^{k-2}\bigl((k-1)|P_eDu|^2-\delta^2\bigr).
	\end{aligned}
	\]
	If $H>0$ and $(k-1)|P_eDu|^2>\delta^2$ at a point of $\Gamma$, then
	$\partial_\nu(h_{e,\delta}^k)>Hh_{e,\delta}^k$ at this point.
	To apply Lemma~\ref{lem:4-1}(a), let's define
	\[
	b=\frac{1+|Du|^2}{2}
	=\frac{|Du-e|^2+|Du+e|^2}{4}.
	\]
	Since $|Du|\leq1$ and the components of $Du$ are harmonic, we have
	\begin{equation}\label{eqn:4-3}
		\tfrac12\leq b\leq1,\qquad Db=D^2u Du,\qquad |Db|\leq |D^2u|,
		\qquad\Delta b=|D^2u|^2 .
	\end{equation}
	On $\Gamma$, we have $|Du|=1$. By \eqref{eqn:3-2}, we have
	$\partial_\nu b=Du\cdot\partial_\nu Du=H=Hb$. Let $t=h_{e,\delta}/b$.
	Since $|P_eDu|\leq|Du|$ and $(1-|Du|^2)^2/(5n)\leq 1-|Du|^2$, we have
	\begin{equation}\label{eqn:4-4}
		h_e^2\leq |Du|^2+\frac{(1-|Du|^2)^2}{5n}\leq1,
		\qquad \delta\leq h_{e,\delta}\leq\sqrt2,\qquad
		\delta\leq t\leq2\sqrt2 .
	\end{equation}
	On $\Gamma$, since $\partial_\nu b=Hb$, we have
	$t\partial_\nu b=Hh_{e,\delta}$. By differentiating $h_{e,\delta}=bt$
	and using Lemma \ref{lem:3-1}, we have
	\begin{equation}\label{eqn:4-5}
		b\partial_\nu t
		=\partial_\nu h_{e,\delta}-t\partial_\nu b
		=H\left(h_{e,\delta}-\frac{\delta^2}{h_{e,\delta}}\right)
		-Hh_{e,\delta}
		=-\frac{H\delta^2}{h_{e,\delta}} .
	\end{equation}
	Let $\mathcal F$ be any nonnegative nondecreasing $C^1$ function on
	$(0,\infty)$, and let $G=b\mathcal F(t)$. On $\Gamma$, by the product
	rule, $\partial_\nu b=Hb$, and \eqref{eqn:4-5}, we have
	\begin{equation}\label{eqn:4-6}
		\begin{aligned}
			\partial_\nu G-HG
			&=\mathcal F(t)(\partial_\nu b-Hb)+b\mathcal F'(t)\partial_\nu t\\
			&=b\mathcal F'(t)\partial_\nu t
			=-\frac{H\delta^2}{h_{e,\delta}}\mathcal F'(t)\leq0 ,
		\end{aligned}
	\end{equation}
	where the last inequality follows from $H\geq0$ and $\mathcal F'(t)\geq0$.
	
	Since $h_{e,\delta}=bt$, by the product rule we have
	$\Delta h_{e,\delta}=t\Delta b+2Db\cdot Dt+b\Delta t$. If $\mathcal F$
	is twice differentiable at $t$, then by this identity and
	\eqref{eqn:4-3} we have
	\begin{equation}\label{eqn:4-7}
		\begin{aligned}
			\Delta G
			&=\mathcal F(t)\Delta b
			+\mathcal F'(t)(b\Delta t+2Db\cdot Dt)
			+b\mathcal F''(t)|Dt|^2\\
			&=\mathcal F(t)\Delta b
			+\mathcal F'(t)(\Delta h_{e,\delta}-t\Delta b)
			+b\mathcal F''(t)|Dt|^2\\
			&=\mathcal F'(t)\Delta h_{e,\delta}
			-(t\mathcal F'(t)-\mathcal F(t))|D^2u|^2
			+b\mathcal F''(t)|Dt|^2 .
		\end{aligned}
	\end{equation}
	
	By Lemma \ref{lem:3-1} and $h_{e,\delta}\leq\sqrt2$, we have
	$\Delta h_{e,\delta}\geq |D^2u|^2/(20\sqrt2 n)$. Let
	$d=1/(40\sqrt2 n)$. If we use the power $s^k$ up to $s=d$ and its tangent
	line for $s>d$, then the first term in \eqref{eqn:4-7} controls the
	second one. We verify this using
	$t\mathcal F'(t)-\mathcal F(t)\leq d\mathcal F'(t)$ in the proof below.
	
	\begin{lemma}\label{lem:4-2}
		For $k=1$ or $k\geq\chi_n$, let $T=\min\{t,d\}$ and
		\[
		F_k(s)=
		\begin{cases}
			s^k,&0<s\leq d,\\
			d^k+kd^{k-1}(s-d),&s>d .
		\end{cases}
		\qquad G_k=bF_k(t),\qquad W_k=T^k .
		\]
		Then $G_k$ and $W_k$ satisfy the hypotheses of
		Lemma \ref{lem:4-1}(c) with some constant $M$ which only depends on $n$.
		Moreover, we have $G_k\leq (1+2\sqrt2/d) kW_k$.
	\end{lemma}
	
	\begin{proof}
		By the definition of $F_k$, we have $F_k'(t)=kT^{k-1}$. If $t\leq d$,
		then $tF_k'(t)-F_k(t)=(k-1)t^k$. If $t>d$, we have
		\[
		tF_k'(t)-F_k(t)=tkd^{k-1}-\bigl(d^k+kd^{k-1}(t-d)\bigr)=(k-1)d^k.
		\]
		Since $T=\min\{t,d\}$ and $k\geq1$, in both cases we have
		\begin{equation}\label{eqn:4-8}
			tF_k'(t)-F_k(t)=(k-1)T^k\leq k d T^{k-1}=dF_k'(t).
		\end{equation}
		The two branches have the same value and first derivative at $d$.
		For fixed $k$ and $\delta>0$, their second derivatives are bounded on the
		respective portions of $[\delta,2\sqrt2]$, hence we know that $F_k'$ is Lipschitz
		on this interval. Since $b$ and $t$ are smooth up to $\Gamma$ from the
		positive side, we know that $G_k=bF_k(t)$ is locally $C^{1,1}$ there. In particular
		its weak Laplacian has no singular measure on $\{t=d\}$.
		
		Now it remains to verify \eqref{eqn:4-7} on $\{t=d\}$. By the implicit
		function theorem and a countable cover, we know that the portion where $Dt\ne0$
		is contained in countably many smooth hypersurfaces and has zero
		$n$-dimensional measure. Fix an interior point $x$ with $t(x)=d$
		and $Dt(x)=0$. Since $t$ is smooth in
		$\Omega$, we have $t(x+z)-d=O(|z|^2)$ and
		$Dt(x+z)=D^2t(x)z+o(|z|)$.
		By the chain rule and the Lipschitz continuity of $F_k'$, we have
		\[
		D(F_k(t))(x+z)
		=F_k'(t(x+z))Dt(x+z)
		=F_k'(d)Dt(x+z)+O(|z|^3).
		\]
		Since $D(F_k(t))(x)=0$, by the Taylor expansion of $Dt$ at $x$,
		we have $D^2(F_k(t))(x)=F_k'(d)D^2t(x)$. Then at these points we may use the
		value $0$ for the coefficient $F_k''(d)$ in \eqref{eqn:4-7}, because
		$Dt(x)=0$. Hence the formula for $\Delta G_k$ holds almost
		everywhere in $\Omega$. By \eqref{eqn:4-6}, we have
		$\partial_\nu G_k\leq HG_k$ on $\Gamma$. Since $F_k'\geq0$ and
		$F_k''\geq0$ with the above convention at $d$, by
		$\Delta h_{e,\delta}\geq2d|D^2u|^2$ and \eqref{eqn:4-7}--\eqref{eqn:4-8},
		we know that almost everywhere in $\Omega$, we have
		\begin{equation}\label{eqn:4-9}
			\begin{aligned}
				\Delta G_k
				&\geq 2dF_k'(t)|D^2u|^2-dF_k'(t)|D^2u|^2+bF_k''(t)|Dt|^2\\
				&=dF_k'(t)|D^2u|^2+bF_k''(t)|Dt|^2\geq0 .
			\end{aligned}
		\end{equation}
		
		By the definition of $T$, $W_k$ is locally Lipschitz up to $\Gamma$.
		Since $b\geq1/2$ and $W_k\leq F_k(t)$, we have $W_k\leq2G_k$. If
		$t\leq d$, then $G_k=bW_k\leq W_k$. If $t>d$, then we have $W_k=d^k$
		and $F_k(t)=(1+k(t-d)/d)W_k$. Since $t\leq2\sqrt2$, $b\leq1$, and
		$k\geq1$, we have $G_k\leq(1+2\sqrt2/d)kW_k$ in both cases.
		
		It remains to prove $|DW_k|^2\leq M G_k\Delta G_k$. We consider two cases.
		
		\smallskip
		\noindent\textbf{Case I.} Suppose that $t<d$. If $k=1$, then $W_1=t$
		and $G_1=h_{e,\delta}$. By \eqref{eqn:4-3} and Lemma \ref{lem:3-1}, we
		have
		\[
		|Dt|=b^{-1}|Dh_{e,\delta}-tDb|
		\leq 2\bigl(\sqrt{1+4/(5n)}+d\bigr)|D^2u|,
		\qquad G_1\Delta G_1\geq |D^2u|^2/(20n) .
		\]
		Thus $|DW_1|^2\leq80n(\sqrt{1+4/(5n)}+d)^2G_1\Delta G_1$.
		If $k\geq\chi_n$, then $W_k=t^k$ and
		$F_k(t)F_k''(t)=\frac{k-1}{k}(F_k'(t))^2$. By \eqref{eqn:4-9}
		and $b\geq1/2$, we obtain
		\[
		G_k\Delta G_k
		\geq b^2 F_k(t)F_k''(t)|Dt|^2
		=b^2\frac{k-1}{k}|DW_k|^2
		\geq \frac{\chi_n-1}{4\chi_n}|DW_k|^2 .
		\]
		
		\smallskip
		\noindent\textbf{Case II.} Suppose that $t\geq d$. If $t>d$, then $W_k$
		is locally constant. If $t(x)=d$ and $Dt(x)=0$, then by the local
		Lipschitz continuity of $s\mapsto\min\{s,d\}^k$ and the estimate
		$t(x+z)-d=O(|z|^2)$, we have $W_k(x+z)-W_k(x)=O(|z|^2)$.
		Hence $DW_k(x)=0$. Since the remaining points with $t=d$ have
		measure zero, we have $DW_k=0$ almost everywhere on $\{t\geq d\}$.
		By $G_k\geq0$ and \eqref{eqn:4-9}, we have $|DW_k|^2\leq M G_k\Delta G_k$
		almost everywhere on this set.
		
		By Cases I and II, we may take
		\[
		M=\max\left\{\frac{4\chi_n}{\chi_n-1},
		80n\bigl(\sqrt{1+4/(5n)}+d\bigr)^2\right\}.
		\]
	\end{proof}
	
	\subsection{Iteration and conclusion}
	
	\begin{lemma}\label{lem:4-3}
		Let $n\geq2$. There are constants $C_0,\epsilon_0>0$, depending only on
		$n$, with the following property. Let $u$ be a classical stable solution in
		$B_R(x_0)\subset\mathbb R^n$ with $|Du|\leq1$ in its positive phase.
		For any unit vector $e$, if
		\[
		\left(R^{-n}\int_{\Omega\cap B_R(x_0)}h_e^2 dx\right)^{1/2}
		\leq\epsilon_0 ,
		\]
		then, for every $x\in\Omega\cap B_{R/2}(x_0)$, we have
		\[
		h_e(x)\leq C_0
		\left(R^{-n}\int_{\Omega\cap B_R(x_0)}h_e^2 dx\right)^{1/2}.
		\]
	\end{lemma}
	
	\begin{proof}
		Let $x=x_0+Ry$ and $v(y)=u(x_0+Ry)/R$. By the discussion in
		Subsection \ref{subsec:2-2}, we know that $v$ is a classical stable solution in
		$B_1$. Since $Dv(y)=Du(x_0+Ry)$, we have $|Dv|\leq1$ in the
		positive phase of $v$. Let $h_e[v]$ and $h_e[u]$ denote the
		quantities in \eqref{eqn:3-4} computed for $v$ and $u$,
		respectively. The gradient identity implies that
		$h_e[v](y)=h_e[u](x_0+Ry)$. The change of variables yields
		\[
		\int_{B_1\cap\{v>0\}}h_e[v]^2 dy
		=R^{-n}\int_{B_R(x_0)\cap\Omega}h_e[u]^2 dx .
		\]
		Since $B_{1/2}$ corresponds to $B_{R/2}(x_0)$, it suffices to prove
		the estimate for $u$ in $B_1$.
		
		Fix $0<\delta\leq1$ and use $T=\min\{h_{e,\delta}/b,d\}$ throughout the following iteration. For $0<r<\rho\leq1$, let $\eta\in C_c^\infty(B_\rho)$ satisfy
		$0\leq\eta\leq1$, $\eta=1$ on $B_r$, and $|D\eta|\leq C/(\rho-r)$.
		For $k=1$ or $k\geq\chi_n$, let $G_k$ and $W_k$ be the ones defined in
		Lemma \ref{lem:4-2}. By Lemma \ref{lem:4-1}(c) and the upper bound
		for $G_k$ in terms of $W_k=T^k$, we have
		\[
		\|T\|_{L^{2\chi_n k}(\Omega\cap B_r)}^{2k}
		\leq \|\eta W_k\|_{L^{2\chi_n}(\Omega)}^2
		\leq \frac{C_3 k^2}{(\rho-r)^2}
		\|T\|_{L^{2k}(\Omega\cap B_\rho)}^{2k} ,
		\]
		where $C_3\geq1$ depends only on the constants in Lemmas \ref{lem:4-1}
		and \ref{lem:4-2} and the cutoff gradient bound. In particular, it is
		independent of $u,k,e,\delta$.
		
		For each $j\geq0$, let $k_j=\chi_n^j$ and $r_j=1/2+2^{-j-1}$, we know that $k_0=1$, $2k_{j+1}=2\chi_n k_j$, and $r_j-r_{j+1}=2^{-j-2}$.
		Hence we have
		\[
		\frac{k_j^2}{(r_j-r_{j+1})^2}=\chi_n^{2j}2^{2j+4}=16(4\chi_n^2)^j .
		\]
		If we take $k=k_j$, $\rho=r_j$, and $r=r_{j+1}$ in the preceding
		inequality, after taking the $2k_j$-th root, we have
		\[
		\|T\|_{L^{2k_{j+1}}(\Omega\cap B_{r_{j+1}})}
		\leq \bigl(16C_3(4\chi_n^2)^j\bigr)^{1/(2k_j)}
		\|T\|_{L^{2k_j}(\Omega\cap B_{r_j})}.
		\]
		Let $C_4$ be the product of these factors for $j\geq0$. It is finite and
		depends only on $n$, because
		\[
		\begin{aligned}
			\log C_4
			&=\frac12\sum_{j=0}^\infty\chi_n^{-j}
			\bigl(\log(16C_3)+j\log(4\chi_n^2)\bigr)\\
			&=\frac{\chi_n}{2(\chi_n-1)}\log(16C_3)
			+\frac{\chi_n}{2(\chi_n-1)^2}\log(4\chi_n^2) .
		\end{aligned}
		\]
		Each factor is at least one, so every partial product is at most $C_4$.
		Since $r_0=1$, by applying the above estimate successively for
		$j=0,\ldots,m-1$, we have
		\begin{equation}\label{eqn:4-10}
			\|T\|_{L^{2k_m}(\Omega\cap B_{r_m})}
			\leq C_4\|T\|_{L^2(\Omega\cap B_1)}
			\qquad(m\geq1).
		\end{equation}
		\smallskip
		\noindent\textbf{Claim.} For every $x\in\Omega\cap B_{1/2}$, we have
		$T(x)\leq C_4\|T\|_{L^2(\Omega\cap B_1)}$.
		
		Let $A_0=C_4\|T\|_{L^2(\Omega\cap B_1)}$. If $T(x)>A_0$ for some
		$x\in\Omega\cap B_{1/2}$, then let $\lambda\in(A_0,T(x))$.
		By continuity, we can choose a ball $B\subset\Omega\cap B_{1/2}$
		centered at $x$ such that $T\geq\lambda$ on $B$. Since $B\subset B_{r_m}$ for every $m$, by
		\eqref{eqn:4-10} we have
		\[
		\lambda |B|^{1/(2k_m)}\leq \|T\|_{L^{2k_m}(B)}
		\leq \|T\|_{L^{2k_m}(\Omega\cap B_{r_m})}\leq A_0 .
		\]
		Since $0<|B|<\infty$ and $2k_m\to\infty$, we have
		$|B|^{1/(2k_m)}\to1$. By taking $m\to\infty$ we obtain
		$\lambda\leq A_0$, a contradiction.
		
		For each $0<\delta\leq1$, we have $T\leq h_{e,\delta}/b\leq2h_{e,\delta}$
		and $h_{e,\delta}^2=h_e^2+\delta^2$. By the claim, for any fixed
		$x\in\Omega\cap B_{1/2}$, we have
		\[
		\min\{h_{e,\delta}(x)/b(x),d\}
		\leq 2C_4\left(\int_{\Omega\cap B_1} h_e^2 dx
		+\delta^2|\Omega\cap B_1|\right)^{1/2}.
		\]
		Since $C_4$ and $b$ are independent of $\delta$, by taking
		$\delta\searrow0$, we have
		\[
		\min\{h_e(x)/b(x),d\}\leq2C_4\|h_e\|_{L^2(\Omega\cap B_1)} .
		\]
		Let $\epsilon_0=d/(4C_4)$. If the smallness assumption of the lemma
		holds, then the right-hand side is at most $d/2$, which implies that the minimum
		on the left equals $h_e(x)/b(x)$. Since $b(x)\leq1$, we obtain the
		desired estimate with $C_0=2C_4$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem \ref{eqn:1-5}]
		Let $e$ be a unit vector, and let
		\[
		A=\left(R^{-n}\int_{\Omega\cap B_R(x_0)}
		\min\{|Du-e|^2,|Du+e|^2\} dx\right)^{1/2}.
		\]
		By \eqref{eqn:3-5}, we have
		\[
		\left(R^{-n}\int_{\Omega\cap B_R(x_0)}h_e^2 dx\right)^{1/2}
		\leq\sqrt{1+4/(5n)} A .
		\]
		Let $\varepsilon=(1+4/(5n))^{-1/2}\epsilon_0$. If $A\leq\varepsilon$,
		then the left-hand side is at most $\epsilon_0$. By
		Lemma \ref{lem:4-3} and $0\leq1-|Du|^2\leq\sqrt{5n} h_e$, we know that for
		every $x\in\Omega\cap B_{R/2}(x_0)$ we have
		\[
		0\leq 1-|Du(x)|^2\leq\sqrt{5n} h_e(x)
		\leq \sqrt{5n+4} C_0 A .
		\]
		Taking the supremum over the nonempty set $\Omega\cap B_{R/2}(x_0)$, we obtain \eqref{eq:star} with $C=\sqrt{5n+4} C_0$.
	\end{proof}
	
	\section{Proof of the general local gradient estimates (Theorem~\ref{thm:general-gradient})~by~De~Giorgi~iteration}\label{sec:general-gradient}

	Let $n\geq2$ and let $u$ be a classical stable solution of
	\eqref{eqn:1-1} in $B_1\subset\mathbb R^n$. Let's write
	$\Omega=\{u>0\}\cap B_1$ and $\Gamma=\partial\{u>0\}\cap B_1$.
	In this section we do not assume that $|Du|\leq1$ in $\Omega$.
	Let $C_n$ denote a positive constant depending only on $n$, which
	may change from line to line.
	Let $e$ be a unit vector. As in Sections~\ref{sec:gradient-defect}
	and~\ref{sec:gradient-estimate-proof}, let
	\[
	\sigma=1-|Du|^2,\qquad h_e^2=|P_eDu|^2+\frac{\sigma^2}{5n},
	\qquad b=\frac{1+|Du|^2}{2}.
	\]
	Since $|P_eDu|^2=|Du|^2-(Du\cdot e)^2$, the integrand on the
	right-hand side of \eqref{eq:weighted-hessian} and \eqref{eq:local-sup}
	is $h_e^2$. Notice that
	\begin{equation}\label{eq:dg-product}
		\begin{aligned}
			|Du-e|^2|Du+e|^2
			&=(1+|Du|^2)^2-4(Du\cdot e)^2\\
			&=\sigma^2+4|P_eDu|^2 .
		\end{aligned}
	\end{equation}
	Since $5n\geq4$, by the definition of $h_e$ we have
	\begin{equation}\label{eq:dg-comparison}
		4h_e^2\leq |Du-e|^2|Du+e|^2\leq 5n h_e^2 .
	\end{equation}
	Since $b^2=|Du|^2+\sigma^2/4$, for every value of $|Du|$ we have
	\[
	b^2-h_e^2=(Du\cdot e)^2+\left(\frac14-\frac1{5n}\right)\sigma^2\geq0 .
	\]

	\subsection{Differential inequalities without the gradient bound}

	In \eqref{eqn:4-6} we used $H\geq0$ on $\Gamma$. Since $\sigma$ may
	change sign, we can no longer use \eqref{eqn:3-3}. For $0<\delta\leq1$,
	let's define
	\begin{equation}\label{eq:dg-h}
		h=(h_e^2+\delta^2b^2)^{1/2},\qquad t=\frac{h}{b}.
	\end{equation}
	Since $b\geq1/2$, we have $h\geq\delta/2$. Hence $h$ and $t$ are
	smooth in $\Omega$ and up to $\Gamma$ from the positive side. By
	$h_e\leq b$, we have
	\begin{equation}\label{eq:dg-range}
		\delta^2\leq t^2=\frac{h_e^2}{b^2}+\delta^2
		\leq1+\delta^2\leq2 .
	\end{equation}

	Let $\nu$ be the outward unit normal to $\Omega$ on $\Gamma$.
	Since $Du=N$ and $D^2u\,\nu=HN$ by \eqref{eqn:2-2}, we still
	have $\partial_\nu Du=H Du$ on $\Gamma$. In fact, the computation
	of \eqref{eqn:2-2} only uses the boundary conditions and
	$\Delta u=0$. Since
	$\sigma=0$ and $b=1$ on $\Gamma$, we have
	\[
	\begin{aligned}
		\partial_\nu b&=Du\cdot\partial_\nu Du=H=Hb,\\
		h\partial_\nu h&=P_eDu\cdot P_e(\partial_\nu Du)
		+\frac{\sigma}{5n}\partial_\nu\sigma+\delta^2b\partial_\nu b
		=H(|P_eDu|^2+\delta^2b^2)=Hh^2 .
	\end{aligned}
	\]
	By dividing the second identity by $h$ and differentiating $t=h/b$,
	we obtain
	\begin{equation}\label{eq:local-robin}
		\partial_\nu h=Hh,\qquad \partial_\nu b=Hb,\qquad
		\partial_\nu t=\frac{b\partial_\nu h-h\partial_\nu b}{b^2}=0
		\quad\text{on }\Gamma .
	\end{equation}

	We claim that
	\begin{equation}\label{eq:dg-interior}
		h\Delta h\geq c_n b|D^2u|^2\quad\text{in }\Omega,
		\qquad c_n=\frac1{20n}.
	\end{equation}
	As in the proof of Lemma~\ref{lem:3-1}, let $p=Du$, $B=D^2u$ and
	$F=(P_ep,\sigma/\sqrt{5n})$. Since $Db=Bp$, $\Delta b=|B|^2$ and
	$F\cdot\Delta F=-2\sigma|B|^2/(5n)$, by taking the Laplacian of
	$h^2=|F|^2+\delta^2b^2$, we have
	\begin{equation}\label{eq:dg-laplacian}
		h\Delta h=|DF|^2+\delta^2|Db|^2-|Dh|^2
		+\left(\delta^2b-\frac{2\sigma}{5n}\right)|B|^2 .
	\end{equation}

	\noindent\textbf{Case I.} If $F=0$, then $p=\pm e$, $\sigma=0$ and $b=1$.
	Since $hDh=(DF)^{\mathsf T}F+\delta^2bDb$, we have $Dh=\delta Db$
	at this point. By \eqref{eqn:3-6} and \eqref{eq:dg-laplacian}, we have
	\[
	h\Delta h=|DF|^2+\delta^2|B|^2
	\geq |B|^2-\left(1-\frac4{5n}\right)|Be|^2
	\geq\frac4{5n}|B|^2 .
	\]

	\noindent\textbf{Case II.} If $F\ne0$, then $h_e=|F|$ is smooth near
	the point under consideration. Since $hDh=h_eDh_e+\delta^2bDb$, we have
	\[
	\begin{aligned}
	&h^2\bigl(|Dh_e|^2+\delta^2|Db|^2-|Dh|^2\bigr)\\
	&\quad=(h_e^2+\delta^2b^2)(|Dh_e|^2+\delta^2|Db|^2)
	-|h_eDh_e+\delta^2bDb|^2\\
	&\quad=\delta^2|bDh_e-h_eDb|^2\geq0 .
	\end{aligned}
	\]
	Hence $|Dh|^2\leq |Dh_e|^2+\delta^2|Db|^2$.
	Let $s=|P_ep|$ and $\theta=F/h_e$. As in Case II of the proof of
	Lemma~\ref{lem:3-1}, let $a,\xi_1,\ldots,\xi_{n-2}$ be an orthonormal
	basis of $e^\perp$ with $P_ep=sa$. If $s=0$, then $a$ may be any
	unit vector in $e^\perp$. Let
	\[
	q_0=\frac{(\sigma a,-\sqrt{5n}\,s)}{\sqrt{5n}\,h_e},
	\qquad q_i=(\xi_i,0)\quad (1\leq i\leq n-2).
	\]
	Since $h_e=|F|$, the vectors $\theta,q_0,\ldots,q_{n-2}$ form an
	orthonormal basis of $e^\perp\times\mathbb R$. By
	$Dh_e=(DF)^{\mathsf T}\theta$, we have
	\[
	E:=|DF|^2-|Dh_e|^2=\sum_{i=0}^{n-2}|(DF)^{\mathsf T}q_i|^2 .
	\]
	By \eqref{eqn:3-9} and $p\cdot a=s$, we have
	\[
	\begin{aligned}
		E&=\frac{|B(\sigma a+2sp)|^2}{\sigma^2+5ns^2}
		    +\sum_{i=1}^{n-2}|B\xi_i|^2,\\
		|\sigma a+2sp|^2&=\sigma^2+4s^2(\sigma+|p|^2)=\sigma^2+4s^2 .
	\end{aligned}
	\]
	If $n=2$, then the sum is zero. Since $h_e>0$, we have
	$\sigma^2+4s^2>0$. Let
	\[
	v_0=\frac{\sigma a+2sp}{\sqrt{\sigma^2+4s^2}},\qquad
	\lambda=\frac{\sigma^2+4s^2}{\sigma^2+5ns^2}\in(0,1] .
	\]
	Then $v_0,\xi_1,\ldots,\xi_{n-2}$ are orthonormal and
	$E=\lambda |Bv_0|^2+\sum_{i=1}^{n-2}|B\xi_i|^2$.
	Since $B$ is symmetric and $\operatorname{tr}B=0$, by the same
	estimate for the last column of $B$ as in the proof of
	\eqref{eqn:3-12}, we have
	\[
	|B|^2\leq(2\lambda^{-1}+n-2)E
	=\frac{n\sigma^2+(14n-8)s^2}{\sigma^2+4s^2}\,E .
	\]
	Thus for either sign of $\sigma$, by \eqref{eq:dg-laplacian} and
	$|Dh|^2\leq |Dh_e|^2+\delta^2|Db|^2$, we obtain
	\begin{equation}\label{eq:dg-E}
		E\geq\frac{\sigma^2+4s^2}{n(\sigma^2+14s^2)}|B|^2,\qquad
		h\Delta h\geq E-\frac{2\sigma}{5n}|B|^2 .
	\end{equation}

	If $\sigma\geq0$, then $0\leq\sigma\leq1$, $s^2\leq1-\sigma$ and
	$b\leq1$. By the computation following \eqref{eqn:3-12}, we have
	\[
	h\Delta h\geq\frac1n\left(
	\frac{\sigma^2+4(1-\sigma)}{\sigma^2+14(1-\sigma)}
	-\frac{2\sigma}{5}\right)|B|^2
	\geq\frac1{20n}|B|^2\geq\frac{b}{20n}|B|^2 .
	\]
	If $\sigma<0$, then $b=1+|\sigma|/2$. Since
	$7(\sigma^2+4s^2)-2(\sigma^2+14s^2)=5\sigma^2\geq0$, by
	\eqref{eq:dg-E} we have
	\[
	h\Delta h\geq\frac1n\left(\frac27+\frac{2|\sigma|}{5}\right)|B|^2
	\geq\frac1{20n}\left(1+\frac{|\sigma|}{2}\right)|B|^2
	=\frac{b}{20n}|B|^2 .
	\]
	This proves \eqref{eq:dg-interior}.

	\subsection{The weighted Hessian estimate}

	Let $k_* =c_n/4$. For any $0\leq k\leq k_*$, let
	\[
	f=h-kb,\qquad G=f_+=b(t-k)_+ .
	\]
	Let $\eta\in C_c^\infty(B_1)$. Since $\eta G$ is locally Lipschitz
	up to $\Gamma$ from the positive side, by Remark~\ref{rem:1-1} we
	can test \eqref{eqn:1-4} with $\eta G$. If $x\in\Omega$,
	$f(x)=0$ and $Df(x)=0$, then
	\[
	0\leq G(x+z)\leq |f(x+z)|=O(|z|^2),\qquad DG(x)=0 .
	\]
	By the implicit function theorem, $\{f=0,\ Df\ne0\}$ is locally a
	smooth hypersurface and hence has measure zero. Thus almost everywhere
	in $\Omega$ we have
	\[
	DG=\mathbf 1_{\{f>0\}}Df,\qquad
	|DG|^2=DG\cdot Df,\qquad G\,DG=G\,Df .
	\]
	Hence
	\[
	\begin{aligned}
		|D(\eta G)|^2-G^2|D\eta|^2
		&=\eta^2|DG|^2+2\eta G D\eta\cdot DG\\
		&=D(\eta^2G)\cdot Df .
	\end{aligned}
	\]
	By applying the divergence theorem to $\eta^2G Df$, which is
	locally Lipschitz up to $\Gamma$ and vanishes near $\partial B_1$,
	we have
	\[
	\begin{aligned}
		0\leq Q_u(\eta G)
		&=\int_\Omega G^2|D\eta|^2 dx-\int_\Omega\eta^2G\Delta f dx
		+\int_\Gamma\eta^2G(\partial_\nu f-HG) dS .
	\end{aligned}
	\]
	By \eqref{eq:local-robin}, we have $\partial_\nu f=H(h-kb)=Hf$.
	Thus on $\Gamma$ we have
	\[
	G(\partial_\nu f-HG)=Hf_+(f-f_+)=0 .
	\]
	Since $0\leq k\leq c_n/4$ and $t\leq\sqrt2$, we have $kt\leq c_n/2$.
	By \eqref{eq:dg-interior} and $\Delta b=|D^2u|^2$, we obtain
	\[
	h\Delta f=h\Delta h-kh\Delta b
	\geq(c_n-kt)b|D^2u|^2\geq\frac{c_n}{2}b|D^2u|^2 .
	\]
	Since $G/h=(1-k/t)_+$, we have
	\[
	\frac{c_n}{2}\int_\Omega\eta^2\left(1-\frac{k}{t}\right)_+
	 b|D^2u|^2 dx
	\leq\int_\Omega\eta^2G\Delta f dx
	\leq\int_\Omega G^2|D\eta|^2 dx .
	\]
	By $G=b(t-k)_+$, we obtain
	\begin{equation}\label{eq:local-truncation}
		\int_{\Omega\cap\{t>k\}}\eta^2\left(1-\frac{k}{t}\right)b|D^2u|^2 dx
		\leq\frac{2}{c_n}\int_\Omega b^2(t-k)_+^2|D\eta|^2 dx .
	\end{equation}

	In particular, if $k=0$, then $t\geq\delta>0$ and $b^2t^2=h^2$.
	Let's choose $\eta=1$ on $B_{1/2}$ with $|D\eta|\leq C$.
	By \eqref{eq:local-truncation}, we have
	\[
	\int_{\Omega\cap B_{1/2}}b|D^2u|^2 dx
	\leq\frac2{c_n}\int_\Omega h_e^2|D\eta|^2 dx
	+\frac{2\delta^2}{c_n}\int_\Omega b^2|D\eta|^2 dx .
	\]
	Since $b$ is bounded on $\overline\Omega\cap\operatorname{supp}\eta$,
	by letting $\delta\searrow0$ we obtain
	\begin{equation}\label{eq:dg-weight-unit}
		\int_{\Omega\cap B_{1/2}}b|D^2u|^2 dx\leq C_n\int_\Omega h_e^2 dx .
	\end{equation}

	\subsection{Gradient bounds and the Sobolev inequality}

	For the remaining estimates, assume that $\Omega\cap B_{1/2}\ne\varnothing$.
	In $\Omega$, let
	\[
	V=(|Du|^2-1)_+,\qquad W=(|Du|-1)_+ ,
	\]
	and let $V=W=0$ in $B_1\setminus\Omega$. We claim that both $V$ and
	$W$ are subharmonic in $B_1$. Indeed, since the components of $Du$ are
	harmonic in $\Omega$, by convexity, for any $\tau>0$ the functions
	\[
	V_\tau=(|Du|^2-1-\tau)_+,\qquad W_\tau=(|Du|-1-\tau)_+
	\]
	are subharmonic in $\Omega$. For each $x\in\Gamma$, since $|Du(x)|=1$,
	by continuity from the positive side there exists $r>0$ such that
	$V_\tau=W_\tau=0$ in $B_r(x)\cap\Omega$. Hence their extensions by zero
	are subharmonic in $B_1$. Since
	\[
	0\leq V-V_\tau\leq\tau,\qquad 0\leq W-W_\tau\leq\tau
	\quad\text{in }B_1,
	\]
	by letting $\tau\searrow0$ in the mean-value inequalities, we obtain
	the claim. In particular, for $Z=V$ or $W$ and $x\in B_{3/4}$, we have
	\begin{equation}\label{eq:dg-mean}
		Z(x)\leq\frac1{|B_{1/8}|}\int_{B_{1/8}(x)}Z(y) dy
		\leq A_n\|Z\|_{L^2(B_1)},\qquad A_n=|B_{1/8}|^{-1/2} .
	\end{equation}

	Let's first prove \eqref{eq:local-sup}. Let $L=\|h_e\|_{L^2(\Omega)}$.
	We may assume that $L<\infty$ in the proof of this estimate.
	Since $V\leq|\sigma|\leq\sqrt{5n}h_e$ in $\Omega$, by
	\eqref{eq:dg-mean} we have
	\[
	\sup_{B_{3/4}}V\leq \sqrt{5n}\,A_n L .
	\]
	Let $L_*=1/(\sqrt{5n}\,A_n)$. Since $h_e\leq b\leq 1+V/2$ in
	$\Omega$, if $L\geq L_*$, then we have
	\[
	\sup_{\Omega\cap B_{1/2}} h_e
	\leq 1+\frac12\sup_{B_{3/4}}V
	\leq 1+\frac{L}{2L_*}\leq\frac{3L}{2L_*} .
	\]
	By squaring, we obtain \eqref{eq:local-sup} in $B_1$ in this case.

	If $L<L_*$, then $\sup_{B_{3/4}} V\leq L/L_*<1$. Hence in
	$\Omega\cap B_{3/4}$ we have
	\begin{equation}\label{eq:dg-b}
		|Du|^2\leq2,\qquad \frac12\leq b\leq\frac32,\qquad
		|Db|^2=|D^2u Du|^2\leq2|D^2u|^2 .
	\end{equation}
	Since $h$ is the norm of $(P_eDu,\sigma/\sqrt{5n},\delta b)$ and
	$D\sigma=-2Db$, by the Cauchy--Schwarz inequality we have
	\[
	|Dh|^2\leq|P_eD^2u|^2+\left(\frac4{5n}+\delta^2\right)|Db|^2
	\leq\left(3+\frac8{5n}\right)|D^2u|^2 .
	\]
	By \eqref{eq:dg-range} and \eqref{eq:dg-b}, we obtain
	\begin{equation}\label{eq:local-dt}
		|Dt|^2=\frac1{b^2}|Dh-tDb|^2
		\leq8\bigl(|Dh|^2+2|Db|^2\bigr)\leq C_n|D^2u|^2
		\quad\text{in }\Omega\cap B_{3/4}.
	\end{equation}

	Let $g$ be locally Lipschitz on $\overline\Omega\cap B_1$ with
	support compactly contained in $B_{3/4}$. Let $q=|g|^\gamma$, where
	$\gamma=2(n-1)/(n-2)$ if $n\geq3$ and $\gamma=2$ if $n=2$.
	By Remark~\ref{rem:1-1} applied in $B_{3/4}$, we can choose the
	smooth approximations of $q$ with supports in a common compact
	subset of $B_{3/4}$. Since $Du\cdot\nu=-1$ on $\Gamma$ and
	$|Du|\leq\sqrt2$ in $\Omega\cap B_{3/4}$, by the same integration
	by parts as in \eqref{eqn:4-2}, we have
	\[
	\int_\Gamma q dS=-\int_\Omega Dq\cdot Du dx
	\leq\sqrt2\int_\Omega|Dq| dx .
	\]
	Let $\widetilde q$ be the extension of $q$ by zero outside $\Omega$.
	As in the proof of Lemma~\ref{lem:4-1}(b), we have
	\[
	|D\widetilde q|(\mathbb R^n)\leq\int_\Omega |Dq| dx+\int_\Gamma q dS
	\leq(1+\sqrt2)\int_\Omega|Dq| dx .
	\]
	By the $BV$ Sobolev inequality \cite[Theorem 3.47]{AFP} and the
	Cauchy--Schwarz inequality, we obtain
	\[
	\begin{aligned}
		\|g\|_{L^{\gamma n/(n-1)}(\Omega)}^\gamma
		&=\|\widetilde q\|_{L^{n/(n-1)}(\mathbb R^n)}
		\leq C_n\int_\Omega|Dq| dx\\
		&\leq C_n\gamma\|g\|_{L^{2(\gamma-1)}(\Omega)}^{\gamma-1}
		    \|Dg\|_{L^2(\Omega)} .
	\end{aligned}
	\]
	If $n\geq3$, then $\gamma n/(n-1)=2(\gamma-1)=2n/(n-2)$.
	If $n=2$, then by H\"older's inequality we have
	\[
	\|g\|_{L^4(\Omega)}^2\leq C_2\|g\|_{L^2(\Omega)}\|Dg\|_{L^2(\Omega)}
	\leq C_2 |B_{3/4}|^{1/4}\|g\|_{L^4(\Omega)}\|Dg\|_{L^2(\Omega)} .
	\]
	In both cases, by dividing by
	$\|g\|_{L^{\gamma n/(n-1)}(\Omega)}^{\gamma-1}$ if it is positive
	and then squaring, we obtain
	\begin{equation}\label{eq:local-sobolev}
		\|g\|_{L^{2\chi_n}(\Omega)}^2\leq C_n\int_\Omega|Dg|^2 dx,\qquad
		\chi_n=\begin{cases}
		n/(n-2),&n\geq3,\\
		2,&n=2 .
		\end{cases}
	\end{equation}

	\subsection{De Giorgi iteration}

	Assume that $L<L_*$. If $k>0$, then the weight $1-k/t$ in
	\eqref{eq:local-truncation} tends to zero as $t\searrow k$.
	As in \cite[Lemma 4.2 and the proof of Theorem 4]{Bellettini},
	let's estimate the gradient of the truncation at a higher level.
	For $0\leq k<\ell\leq k_*$, let $w_\ell=(t-\ell)_+$ and
	let $\eta\in C_c^\infty(B_{3/4})$ be nonnegative. By the chain
	rule, $Dw_\ell=\mathbf 1_{\{t>\ell\}}Dt$ almost everywhere.
	If $t>\ell$, then
	\[
	1-\frac{k}{t}\geq1-\frac{k}{\ell}=\frac{\ell-k}{\ell}>0 .
	\]
	Since $1/2\leq b\leq3/2$ in $\Omega\cap B_{3/4}$, by
	\eqref{eq:local-dt} and \eqref{eq:local-truncation}, we have
	\begin{align*}
	 \int_\Omega \eta^2|Dw_\ell|^2 dx
	 &\leq C_n\int_{\Omega\cap\{t>\ell\}}\eta^2|D^2u|^2 dx\\*
	 &\leq C_n\frac{\ell}{\ell-k}
	        \int_{\Omega\cap\{t>k\}}\eta^2(1-k/t)b|D^2u|^2 dx\\*
	 &\leq C_n\frac{\ell}{\ell-k}
	        \int_\Omega (t-k)_+^2|D\eta|^2 dx .
	\end{align*}
	By \eqref{eq:local-sobolev} applied to $\eta w_\ell$, since
	$w_\ell\leq(t-k)_+$ and $\ell/(\ell-k)\geq1$, we obtain
	\begin{align}
	 \|\eta w_\ell\|_{L^{2\chi_n}(\Omega)}^2
	 &\leq C_n\int_\Omega\bigl(\eta^2|Dw_\ell|^2
	                         +w_\ell^2|D\eta|^2\bigr) dx\nonumber\\
	 &\leq C_n\frac{\ell}{\ell-k}
	            \int_\Omega (t-k)_+^2|D\eta|^2 dx .\label{eq:local-lift}
	\end{align}

	Let $0<K\leq k_*$. For each $j\geq0$, let
	\[
	k_j=K(1-2^{-j}),\qquad r_j=\frac12+2^{-j-2},\qquad
	Y_j=\int_{\Omega\cap B_{r_j}}(t-k_j)_+^2 dx .
	\]
	Notice that $k_0=0$, $r_0=3/4$, $k_j\nearrow K$ and $r_j\searrow1/2$.
	Since $r_j-r_{j+1}=2^{-j-3}$, we can choose
	$\eta_j\in C_c^\infty(B_{r_j})$ such that
	\[
	0\leq\eta_j\leq1,\qquad \eta_j=1\quad\text{on }B_{r_{j+1}},
	\qquad |D\eta_j|\leq\frac{C}{r_j-r_{j+1}}=8C\,2^j .
	\]
	Since $k_{j+1}-k_j=K2^{-j-1}$, we have
	\[
	\frac{k_{j+1}}{k_{j+1}-k_j}
	=\frac{1-2^{-j-1}}{2^{-j-1}}=2^{j+1}-1 .
	\]
	By taking $k=k_j$, $\ell=k_{j+1}$ and $\eta=\eta_j$ in
	\eqref{eq:local-lift}, we obtain
	\[
	\|\eta_j(t-k_{j+1})_+\|_{L^{2\chi_n}(\Omega)}^2
	\leq C_n 2^{j+1}2^{2j}Y_j .
	\]

	Let $S_{j+1}=\Omega\cap B_{r_{j+1}}\cap\{t>k_{j+1}\}$. On $S_{j+1}$
	we have $t-k_j\geq K2^{-j-1}$. Hence
	\[
	K^2 2^{-2j-2}|S_{j+1}|
	\leq\int_{S_{j+1}}(t-k_j)_+^2 dx\leq Y_j .
	\]
	Let $\beta=1-1/\chi_n$. If $n\geq3$, then $\beta=2/n$. If $n=2$,
	then $\beta=1/2$. Since $\eta_j=1$ on $S_{j+1}$, by H\"older's
	inequality with exponents $\chi_n$ and $\chi_n/(\chi_n-1)$ we have
	\[
	\begin{aligned}
		Y_{j+1}
		&=\int_{S_{j+1}}\eta_j^2(t-k_{j+1})_+^2 dx\\
		&\leq\|\eta_j(t-k_{j+1})_+\|_{L^{2\chi_n}(\Omega)}^2
		|S_{j+1}|^\beta\\
		&\leq C_n 2^{3j+1}Y_j\left(\frac{2^{2j+2}}{K^2}Y_j\right)^\beta
		\leq C_0 D_n^j K^{-2\beta}Y_j^{1+\beta},
	\end{aligned}
	\]
	where $D_n=2^{3+2\beta}$ and $C_0\geq1$ depends only on $n$.
	In particular, $C_0$ is independent of $K,j,e,\delta$ and $u$.

	Let $Z_j=Y_j/K^2$. By dividing the preceding inequality by $K^2$,
	we have
	\[
	Z_{j+1}\leq C_0 D_n^j\frac{Y_j^{1+\beta}}{K^{2+2\beta}}
	=C_0 D_n^j Z_j^{1+\beta}.
	\]
	Let $\alpha_n=C_0^{-1/\beta}D_n^{-1/\beta^2}$. We claim that if
	$Z_0\leq\alpha_n$, then $Z_j\leq\alpha_n D_n^{-j/\beta}$ for all
	$j\geq0$. Indeed, if the estimate holds for $j$, then by
	$C_0\alpha_n^\beta=D_n^{-1/\beta}$ we have
	\[
	Z_{j+1}\leq C_0D_n^j(\alpha_n D_n^{-j/\beta})^{1+\beta}
	=\alpha_n D_n^{-(j+1)/\beta}.
	\]
	By induction we obtain the claim.

	Since $\Omega\cap B_{1/2}$ is nonempty and $\delta\leq t\leq\sqrt2$,
	we have
	\[
	0<Y_0=\int_{\Omega\cap B_{3/4}}t^2 dx\leq2|B_{3/4}| .
	\]
	If $Y_0\leq\alpha_n k_*^2$, then let $K=(Y_0/\alpha_n)^{1/2}$.
	We have $0<K\leq k_*$ and $Z_0=\alpha_n$. By the claim,
	\[
	\int_{\Omega\cap B_{1/2}}(t-K)_+^2 dx
	\leq Y_j=K^2Z_j\leq Y_0 D_n^{-j/\beta}\longrightarrow0 .
	\]
	By continuity, we have $t\leq K$ in $\Omega\cap B_{1/2}$.
	If $Y_0>\alpha_n k_*^2$, then by \eqref{eq:dg-range} we have
	\[
	t^2\leq2\leq\frac{2}{\alpha_n k_*^2}\,Y_0 .
	\]
	Thus in both cases we obtain
	\[
	\sup_{\Omega\cap B_{1/2}}t^2
	\leq\max\left\{\frac1{\alpha_n},\frac{2}{\alpha_n k_*^2}\right\}
	\int_{\Omega\cap B_{3/4}}t^2 dx .
	\]

	Since $h=bt$ and $1/2\leq b\leq3/2$ in $\Omega\cap B_{3/4}$, we have
	\[
	\begin{aligned}
		\sup_{\Omega\cap B_{1/2}}h_e^2
		&\leq\frac94\sup_{\Omega\cap B_{1/2}}t^2\\
		&\leq C_n\int_{\Omega\cap B_{3/4}}
			\left(\frac{h_e^2}{b^2}+\delta^2\right) dx
		\leq C_n\left(4L^2+\delta^2|B_{3/4}|\right).
	\end{aligned}
	\]
	Since $L$ and $C_n$ are independent of $\delta$, by letting
	$\delta\searrow0$ we obtain the desired estimate if $L<L_*$.
	Combining this with the case $L\geq L_*$, we have
	\begin{equation}\label{eq:dg-sup-unit}
		\sup_{\Omega\cap B_{1/2}} h_e^2\leq C_n\int_\Omega h_e^2 dx .
	\end{equation}

	\subsection{The two-slope estimate}

	\begin{proof}[Proof of Theorem~\ref{thm:general-gradient}]
		Let $u$ be as in the statement of the theorem. Let's first prove
		\eqref{eq:weighted-hessian} and \eqref{eq:local-sup} for any ball
		$B_R(x_0)$. Let $x=x_0+Ry$, $v(y)=u(x_0+Ry)/R$ and
		$\Omega_v=\{v>0\}\cap B_1$. By Subsection~\ref{subsec:2-2}, $v$ is a
		classical stable solution in $B_1$. Since $Dv(y)=Du(x)$ and
		$D^2v(y)=R D^2u(x)$, we have $h_e[v](y)=h_e[u](x)$ and
		$b[v](y)=b[u](x)$. By changing variables, we have
		\[
		\begin{aligned}
			\int_{\Omega_v} h_e[v]^2 dy
			&=R^{-n}\int_{\Omega\cap B_R(x_0)}h_e[u]^2 dx,\\
			\int_{\Omega_v\cap B_{1/2}} b[v]|D^2v|^2 dy
			&=R^{2-n}\int_{\Omega\cap B_{R/2}(x_0)}b[u]|D^2u|^2 dx .
		\end{aligned}
		\]
		By \eqref{eq:dg-weight-unit} applied to $v$ and
		$R^{-n}/R^{2-n}=R^{-2}$, we obtain \eqref{eq:weighted-hessian}.
		Assume that $\Omega\cap B_{R/2}(x_0)\ne\varnothing$. Since
		\[
		\sup_{\Omega_v\cap B_{1/2}}h_e[v]^2
		=\sup_{\Omega\cap B_{R/2}(x_0)}h_e[u]^2 ,
		\]
		by \eqref{eq:dg-sup-unit} applied to $v$, we obtain
		\eqref{eq:local-sup} for every $R>0$ and $x_0$ as in the theorem.

		For any $p\in\mathbb R^n$, let $d_e(p)=\min\{|p-e|,|p+e|\}$.
		Since $d_e(Dv(y))=d_e(Du(x))$, we have
		\[
		\int_{\Omega_v}d_e(Dv)^2 dy=R^{-n}\int_{\Omega\cap B_R(x_0)}d_e(Du)^2 dx .
		\]
		Hence it suffices to prove \eqref{eq:two-slopes} in $B_1$.
		Let's write $u$ for the solution in $B_1$ and $\Omega$ for its
		positive phase. Let $\epsilon=\|d_e(Du)\|_{L^2(\Omega)}$.
		If $\epsilon=\infty$, then \eqref{eq:two-slopes} is immediate.
		Let $\epsilon<\infty$. Since $h_e^2$ contains the term
		$(1-|Du|^2)^2/(5n)$, we do not assume that $h_e\in L^2(\Omega)$.
		We will only use \eqref{eq:local-sup} on balls contained in $B_{3/4}$.

		By the reverse triangle inequality, we have
		$W=(|Du|-1)_+\leq d_e(Du)$ in $\Omega$. Since $W=0$ in
		$B_1\setminus\Omega$, by \eqref{eq:dg-mean} we have
		\[
		\sup_{B_{3/4}} W\leq A_n\|W\|_{L^2(B_1)}\leq A_n\epsilon .
		\]
		If $A_n\epsilon\geq1$, then in $\Omega\cap B_{1/2}$ we have
		\[
		d_e(Du)\leq1+|Du|\leq2+W\leq2+A_n\epsilon\leq3A_n\epsilon .
		\]

		If $A_n\epsilon<1$, then $|Du|\leq 1+W\leq2$ in
		$\Omega\cap B_{3/4}$. Since $|e|=1$, for any $p\in\mathbb R^n$
		we have
		\[
		1\leq\frac{|p-e|^2+|p+e|^2}{2}
		\leq\max\{|p-e|^2,|p+e|^2\}\leq(1+|p|)^2 .
		\]
		By multiplying by $d_e(p)^2$ and taking $p=Du$, we obtain
		\[
		d_e(Du)^2\leq |Du-e|^2|Du+e|^2\leq9d_e(Du)^2
		\quad\text{in }\Omega\cap B_{3/4}.
		\]
		Hence by \eqref{eq:dg-comparison}, we have
		\[
		d_e(Du)^2\leq5n h_e^2,\qquad
		\int_{\Omega\cap B_{3/4}}h_e^2 dy
		\leq\frac94\int_{\Omega\cap B_{3/4}}d_e(Du)^2 dy
		\leq\frac94\epsilon^2 .
		\]

		Let $x\in\Omega\cap B_{1/2}$. Since
		$B_{1/4}(x)\subset B_{3/4}$, the restriction of $u$ to $B_{1/4}(x)$
		is classical and stable. Since $x\in\Omega\cap B_{1/8}(x)$, by
		\eqref{eq:local-sup} with $x_0=x$ and $R=1/4$, we have
		\[
		\begin{aligned}
			d_e(Du(x))^2
			&\leq5n\sup_{\Omega\cap B_{1/8}(x)}h_e^2\\
			&\leq5n C_n 4^n\int_{\Omega\cap B_{1/4}(x)}h_e^2 dy
			\leq\frac{45n}{4}C_n 4^n\epsilon^2 .
		\end{aligned}
		\]
		By taking square roots and then the supremum over $x$, in both
		cases we have
		\[
		\sup_{\Omega\cap B_{1/2}}d_e(Du)\leq C_n\epsilon .
		\]
		Returning to $B_R(x_0)$, by applying this estimate to $v$ and
		changing variables, we obtain
		\[
		\begin{aligned}
			\sup_{\Omega\cap B_{R/2}(x_0)}d_e(Du)
			&=\sup_{\Omega_v\cap B_{1/2}}d_e(Dv)\\
			&\leq C_n\left(R^{-n}\int_{\Omega\cap B_R(x_0)}
				d_e(Du)^2 dx\right)^{1/2}.
		\end{aligned}
		\]
		This proves \eqref{eq:two-slopes}.

		Finally, for every $p\in\mathbb R^n$, we have
		\[
		1-|p|^2\leq(1-|p|^2)_+=(1+|p|)(1-|p|)_+
		\leq2(1-|p|)_+\leq2d_e(p).
		\]
		By \eqref{eq:two-slopes}, we obtain \eqref{eq:general-defect}
		after increasing $C_n$ if necessary.
	\end{proof}

	\section{Rigidity from the local gradient estimate}\label{sec:rigidity}
	
	\subsection{Scaling and the critical dimension}\label{subsec:2-2}
	
	Let $u$ be a classical solution of \eqref{eqn:1-1} in a domain $A$.
	For any fixed $x_0\in\mathbb R^n$ and $L>0$, let $x=S(y):=x_0+Ly$
	and $v(y):=u(x)/L$. By the chain rule, we have
	\[
	Dv(y)=Du(x),\qquad D^2v(y)=L D^2u(x).
	\]
	The positive phase and the free boundary of $v$ are $S^{-1}(\Omega)$
	and $S^{-1}(\Gamma)$, respectively. Since $S$ is a translation and
	dilation,  we know that $S^{-1}(\Gamma)$ is smooth and $S^{-1}(\Omega)$ is locally
	on one side. The smoothness of $u$ up to $\Gamma$ from the positive
	side carries over to $v$. By the chain rule identities above and
	\eqref{eqn:1-1}, we have $\Delta v=0$ in $S^{-1}(\Omega)$ and
	$v=0$, $|Dv|=1$ on $S^{-1}(\Gamma)$. Hence $v$ is a classical solution
	of \eqref{eqn:1-1} in $S^{-1}(A)$.
	
	Now assume that $u$ is a stable solution. For any
	$\psi\in C_c^\infty(S^{-1}(A))$, let $\phi(x):=\psi(S^{-1}(x))$. Then
	$D_y\psi(y)=L D_x\phi(x)$ and $dy=L^{-n} dx$. Let $N_v$ be the
	unit normal to $S^{-1}(\Gamma)$ pointing into $S^{-1}(\Omega)$. Since $Dv(y)=Du(x)$, we have
	$N_v(y)=N(x)$ on the free boundary. Let $\tau_1,\ldots,\tau_{n-1}$
	be an orthonormal tangent basis at $x=S(y)$. Since $DS=L I$, the
	tangent spaces at $x$ and $y$ coincide as subspaces of $\mathbb R^n$.
	By differentiating $N_v(y)=N(S(y))$ along the free boundary and using
	the surface-area scaling, we have
	\[
	H_v(y)=\sum_{i=1}^{n-1}D_{\tau_i}N_v(y)\cdot\tau_i
	=L\sum_{i=1}^{n-1}D_{\tau_i}N(x)\cdot\tau_i
	=LH(x),\qquad dS_y=L^{1-n} dS_x .
	\]
	By changing variables in \eqref{eqn:1-4}, we have
	\begin{align*}
		Q_v(\psi)
		&=L^{-n}L^2\int_\Omega |D\phi|^2 dx
		-L^{1-n}L\int_\Gamma H\phi^2 dS\\
		&=L^{2-n}Q_u(\phi)\geq0 .
	\end{align*}
	By Remark \ref{rem:1-1}, we know that $v$ is stable.
	
	Following \cite[Definition 4.1]{FRS}, let $n_*$ be the smallest dimension
	$n\geq2$ in which there exists a global one-homogeneous stable solution $v$
	with $0\in\partial\{v>0\}$, classical away from the origin, and different
	from every half-space solution. Since $v(sx)=sv(x)$ for all $s>0$, its
	positive phase and free boundary are invariant under dilations about the
	origin. We call such a solution a cone. The condition
	$0\in\partial\{v>0\}$ implies that $v$ is nonzero.

	By \cite{DJ} (see also \cite[Theorem 5]{FRSurvey}), there exists a
	nonflat one-homogeneous global minimizer $v$ in $\mathbb R^7$ with
	the origin as its only singular free boundary point. Let's verify
	the two variation conditions even if the support of the vector field
	contains the origin.

	Let $D\Subset\mathbb R^7$ be a bounded open set and let
	$X\in C_c^\infty(D;\mathbb R^7)$. Extend $X$ by zero outside $D$
	and let $\Phi_t(x)=x+tX(x)$. If $|t|\|DX\|_\infty<1/2$, then for
	any $y\in\mathbb R^7$ the map $x\mapsto y-tX(x)$ is a contraction.
	Hence $\Phi_t$ is one-to-one and onto. Since $\Phi_t$ is the identity
	outside the support of $X$ and $D\Phi_t=I+tDX$ is invertible,
	$\Phi_t$ is a diffeomorphism of $D$ onto itself.
	Let $\Psi_t=\Phi_t^{-1}$ and $M_t(y)=I+tDX(\Psi_t(y))$.
	Since $|M_t(y)z|\geq(1-|t|\|DX\|_\infty)|z|\geq |z|/2$ and
	$M_0=I$, we have $\det M_t(y)\geq2^{-7}$.
	By the chain rule for Sobolev functions and the change of variables
	$y=\Phi_t(x)$, we have
	\[
	J(v\circ\Phi_t;D)=\int_D
	\frac{|M_t(y)^{\mathsf T}Dv(y)|^2+\mathbf 1_{\{v>0\}}(y)}
	     {\det M_t(y)}\,dy .
	\]
	For fixed $y$, let $Y(t)=\Psi_t(y)$. By differentiating
	$Y(t)+tX(Y(t))=y$ twice, we have
	\[
	M_tY'=-X(Y),\qquad
	M_tY''=-2DX(Y)Y'-tD^2X(Y)[Y',Y'] .
	\]
	Since $\|M_t^{-1}\|\leq2$ in the operator norm and $X$ is smooth
	with compact support, we have
	$|Y'|+|Y''|+|\partial_t M_t|+|\partial_t^2 M_t|\leq C_X$
	for all sufficiently small $|t|$. Hence by $\det M_t\geq2^{-7}$
	and $v\in H^1_{\mathrm{loc}}(\mathbb R^7)$, for $k=1,2$ we have
	\[
	\left|\partial_t^k\left(
	\frac{|M_t^{\mathsf T}Dv|^2+\mathbf 1_{\{v>0\}}}{\det M_t}
	\right)\right|\leq C_X(1+|Dv|^2)\in L^1(D).
	\]
	Thus we can differentiate twice under the integral sign. Let $B$ be
	a ball containing $\overline D$. Since $v\circ\Phi_t=v$ outside
	$\operatorname{supp}X$, by the minimality of $v$ we have
	\[
	J(v\circ\Phi_t;D)-J(v;D)=J(v\circ\Phi_t;B)-J(v;B)\geq0 .
	\]
	Hence
	\[
	\left.\frac{d}{dt}\right|_{t=0}J(v\circ\Phi_t;D)=0,\qquad
	\left.\frac{d^2}{dt^2}\right|_{t=0}J(v\circ\Phi_t;D)\geq0 .
	\]
	By \cite[Definition 3.2]{FRS}, $v$ is stationary and stable in
	$\mathbb R^7$. Thus $n_*\leq7$.

	Let's recall the classification of stable cones in
	\cite[Section 2.1, Theorem 3 and Remark 4]{FRSurvey}. Let $2\leq m\leq6$
	and let $v:\mathbb R^m\to[0,\infty)$ be nonzero and one-homogeneous.
	Assume that $v$ is a classical solution of \eqref{eqn:1-1} away from
	the origin. Thus near each nonzero free boundary point, after a
	rotation, $\{v>0\}$ is the subgraph of a smooth function. If for every smooth
	domain $D\Subset\mathbb R^m\setminus\{0\}$ and
	$X\in C_c^\infty(D;\mathbb R^m)$ we have
	\[
	\left.\frac{d}{dt}\right|_{t=0}J(v\circ(\mathrm{Id}+tX);D)=0,\qquad
	\left.\frac{d^2}{dt^2}\right|_{t=0}J(v\circ(\mathrm{Id}+tX);D)\geq0 ,
	\]
	then $v(x)=(e\cdot x)_+$ for some unit vector $e$.

	If $n_*\leq6$, let $v$ be a cone as in the definition of $n_*$.
	Since $v$ is classical away from the origin, the above graph condition
	holds. In particular, the zero phase has density $1/2$ at each nonzero
	free boundary point, which excludes the wedge $|e\cdot x|$.
	By \cite[Definition 3.2]{FRS}, the two variation conditions hold for
	all compactly supported smooth vector fields in $\mathbb R^{n_*}$,
	hence also for those supported away from the origin. By the above
	classification with $m=n_*$, we have $v(x)=(e\cdot x)_+$, which
	contradicts the definition of $n_*$. Thus $n_*=7$.

	\subsection{Global rigidity}
	If $n=6$ and $D^2u$ is nonzero somewhere in $\Omega$, then after a
	rescaling we can apply the blow-down estimate since $6<n_*$. By this
	estimate we verify the smallness assumption in
	Theorem \ref{eqn:1-5} on large balls.
	
	\begin{proof}[Proof of Theorem \ref{thm:1-1}]
		If $\Gamma=\varnothing$, then $\Omega$ is both open and closed in
		$\mathbb R^n$, so either $\Omega=\varnothing$ or $\Omega=\mathbb R^n$.
		If $\Omega=\varnothing$, then $u\equiv0$. If $\Omega=\mathbb R^n$, then
		$u$ is positive and harmonic on $\mathbb R^n$. In this case, by
		Liouville's theorem \cite[Theorem 3.1]{ABR}, $u$ is constant. Let us now
		assume that $\Gamma\ne\varnothing$.
		
		\noindent\textbf{Case I.} Suppose that $n=6$. We prove by contradiction
		that $D^2u=0$ in $\Omega$. Take $x_*\in\Omega$ and indices $i,j$ for which
		$\partial_{ij}u(x_*)\ne0$. Fix $x_0\in\Gamma$ and choose
		\[
		L>\max\{|x_*-x_0|,|\partial_{ij}u(x_*)|^{-1}\}.
		\]
		Let $v(y):=u(x_0+Ly)/L$ and $\Omega_v:=\{v>0\}$. By
		Subsection \ref{subsec:2-2}, we know that $v$ is an entire classical stable solution
		with $0\in\partial\Omega_v$. Let $y_*:=(x_*-x_0)/L$. By the choice of
		$L$, we have
		\[
		v(y_*)=\frac{u(x_*)}{L}>0,\qquad |y_*|<1,\qquad
		|\partial_{ij}v(y_*)|=L|\partial_{ij}u(x_*)|>1.
		\]
		By continuity, we have $|\partial_{ij}v|>1$ in a neighborhood of $y_*$
		in $B_1\cap\Omega_v$, and hence $\|D^2v\|_{L^\infty(B_1\cap\Omega_v)}\geq1$.
		By the argument preceding \eqref{eqn:1-4}, we have
		$v\in H^1_{\mathrm{loc}}(\mathbb R^6)$, its weak gradient is its
		classical gradient on $\Omega_v$ extended by zero, and $v$ is
		stationary as required by \cite[(3.3)--(3.4)]{FRS}. By this stationarity and \eqref{eqn:1-3}, we know that $v$ is
		stable in the sense of \cite[Definition 3.2]{FRS}. Since $v$ is entire,
		by \cite[Lemma 3.2]{CFFS}, we have $|Dv|\leq1$ in $\Omega_v$.
		
		Since $6<n_*$, we can apply \cite[Proposition 4.12]{FRS}. For each
		$R>0$, let $e_R$ be the unit vector from that proposition and let
		$V_R(x):=|e_R\cdot x|$. Then we have
		\[
		\frac{1}{R^6}\int_{B_R}|Dv-DV_R|^2 dx\leq \omega(R^{-1})^2,
		\qquad \lim_{s\searrow0}\omega(s)=0 .
		\]
		Here we use the weak gradients of $v$ and $V_R$. If $e_R\cdot x\ne0$, then
		$DV_R(x)=\operatorname{sgn}(e_R\cdot x)e_R$. Hence we know that $|Dv-DV_R|^2$ is one of the two quantities $|Dv-e_R|^2$
		and $|Dv+e_R|^2$, at almost every point
		of $\Omega_v$. By taking their minimum and integrating, we have
		\begin{equation}\label{eq:blowdown-min}
			\frac{1}{R^6}\int_{\Omega_v\cap B_R}
			\min\{|Dv-e_R|^2,|Dv+e_R|^2\} dx
			\leq \frac{1}{R^6}\int_{B_R}|Dv-DV_R|^2 dx .
		\end{equation}
		
		Let $\varepsilon$ be the constant in Theorem \ref{eqn:1-5}
		for $n=6$. Since $\omega(s)\to0$ as $s\searrow0$, there exists $R_0>0$
		such that $\omega(R^{-1})\leq\varepsilon$ for all $R\geq R_0$. Let
		$y\in\Omega_v$. If $R>\max\{R_0,2|y|\}$, then
		$y\in\Omega_v\cap B_{R/2}$. Since $v$ is entire, its restriction
		to $B_R$ is classical and stable, and $|Dv|\leq1$ in
		$\Omega_v\cap B_R$. By \eqref{eq:blowdown-min}, the normalized
		integral with $e=e_R$ is bounded by $\omega(R^{-1})^2\leq\varepsilon^2$.
		By applying Theorem \ref{eqn:1-5}, and by \eqref{eq:star},
		we have
		\[
		0\leq 1-|Dv(y)|^2\leq C\omega(R^{-1}).
		\]
		Since the constant $C$ in \eqref{eq:star} is independent of both $R$
		and the direction $e_R$, we may let $R\to\infty$ with $y$ fixed. Then
		we have $|Dv(y)|=1$. Since $y$ was arbitrary and
		$\Delta v=0$ in $\Omega_v$, we have
		\[
		0=\Delta |Dv|^2=2|D^2v|^2+2Dv\cdot D\Delta v=2|D^2v|^2
		\qquad\text{in }\Omega_v .
		\]
		Since $y_*\in\Omega_v$, we have $\partial_{ij}v(y_*)=0$, which contradicts
		$|\partial_{ij}v(y_*)|>1$. Hence $D^2u=0$ in $\Omega$ if $n=6$.
		
		\noindent\textbf{Case II.} Suppose that $2\leq n\leq5$. Let $U(x,y):=u(x)$
		for $(x,y)\in\mathbb R^n\times\mathbb R^{6-n}$. The positive phase and
		the free boundary of $U$ are $\Omega\times\mathbb R^{6-n}$ and
		$\Gamma\times\mathbb R^{6-n}$, respectively. The product boundary is
		nonempty and smooth, and the positive phase lies locally on one side.
		Since $U$ is independent of $y$, we have $\Delta U=\Delta u=0$ in
		the positive phase and $U=0$, $|DU|=|Du|=1$ on the free boundary.
		Thus $U$ is classical. Let $N_U=(N,0)$ be the inward unit normal to the
		product boundary, $\tau_1,\ldots,\tau_{n-1}$ be a local orthonormal tangent frame along
		$\Gamma$, and $f_1,\ldots,f_{6-n}$ be the coordinate vectors in
		$\mathbb R^{6-n}$. Since $N_U$ is independent of $y$, by taking
		the tangential divergence, we know that
		\[
		\begin{aligned}
			H_U
			&=\sum_{i=1}^{n-1} D_{(\tau_i,0)}N_U\cdot(\tau_i,0)
			+\sum_{j=1}^{6-n}D_{(0,f_j)}N_U\cdot(0,f_j)\\
			&=\sum_{i=1}^{n-1}D_{\tau_i}N\cdot\tau_i=H .
		\end{aligned}
		\]
		Notice that the product surface element is $dS_x dy$.
		For any test function $\phi\in C_c^\infty(\mathbb R^6)$ and for each fixed $y$, let's
		test the stability of $u$ with $\phi(\cdot,y)$. By Fubini's theorem,
		we have
		\[
		Q_U(\phi)=\int_{\mathbb R^{6-n}}Q_u(\phi(\cdot,y)) dy
		+\int_{\Omega\times\mathbb R^{6-n}}|D_y\phi|^2 dx dy\geq0 .
		\]
		By Remark \ref{rem:1-1}, we know that $U$ is stable. By Case I, we have
		$D^2U=0$ in $\Omega\times\mathbb R^{6-n}$. Since
		$U(x,y)=u(x)$, we have $D^2u=0$ in $\Omega$.
		
		In both cases, we have $D^2u=0$ in $\Omega$.
		Let $O$ be a connected component of $\Omega$. Since $D^2u=0$, $Du$
		is locally constant and therefore constant on $O$. Subtracting the
		corresponding linear function leaves a constant on $O$, so $u=\ell$
		there for an affine function $\ell$. Since $\Gamma\ne\varnothing$,
		$O$ is a proper nonempty open subset of $\mathbb R^n$ and has
		nonempty boundary. We claim that $\partial O\subset\Gamma$. Indeed, if a point of
		$\partial O$ were in $\Omega$, then a small ball about that point would
		lie in $\Omega$ and would meet $O$. By the connectedness, the whole ball
		would lie in $O$, which is a contradiction. Hence we must have $u=0$ on $\partial O$. Since
		$u=\ell$ on $O$, by the continuity we have $\ell=0$ on $\partial O$. By
		approaching any point of $\partial O$ from $O$ and using the Bernoulli
		condition, we have $|D\ell|=1$. Since $\ell>0$ on $O$ and $\ell=0$ on its
		boundary, we know that $O$ is relatively open and closed in $\{\ell>0\}$. By
		connectedness of the half-space, we have $O=\{\ell>0\}$.
		
		Let $n_1$ and $n_2$ be the unit inward normals to two open half-spaces.
		If $n_1+n_2\ne0$, then for $i=1,2$ we have
		\[
		n_i\cdot(n_1+n_2)=1+n_1\cdot n_2>0.
		\]
		Hence $s(n_1+n_2)$ belongs to both half-spaces for all sufficiently large
		$s$. If two half-spaces are disjoint, then their normals are opposite.
		Since three unit vectors cannot be pairwise opposite, there are at most
		two components of $\Omega$.
		
		If $\Omega$ has one component, then for its unit inward normal $e$ we
		have $u(x)=(e\cdot x-a)_+$ for some $a\in\mathbb R$. If $\Omega$ has two
		components, then let $e$ be the unit inward normal to the first
		component, so that it has the form $\{e\cdot x>b\}$. Since the normals
		are opposite, the second component has the form $\{e\cdot x<a\}$.
		Since the components are disjoint, we have $a\leq b$. If $a=b$, then the positive
		phase would lie on both sides of the same free boundary plane, contrary
		to the one-sidedness of a classical solution.
		Thus $a<b$. Since $u$ vanishes on each boundary plane and has unit gradient
		pointing into the corresponding half-space, we obtain
		$u(x)=(e\cdot x-b)_++(a-e\cdot x)_+$. This proves Theorem \ref{thm:1-1}.
	\end{proof}

	\subsection{Local Hessian and free-boundary curvature estimates}
	\label{subsec:local-curvature}

	\begin{proof}[Proof of Corollary~\ref{cor:local-curvature}]
		If $n=1$, then $u''=0$ on each positive interval. Let $2\leq n\leq6$.
		Let $v(y)=u(x_0+Ry)/R$. By Subsection~\ref{subsec:2-2}, $v$ is a
		classical stable solution in $B_2$ with $0\in\Gamma_v$. Since
		$D^2v(y)=R D^2u(x_0+Ry)$, it suffices to prove the Hessian
		estimate for $R=1$ and $x_0=0$.

		\smallskip
		\noindent\textbf{Rescaling near the free boundary.}
		If the estimate fails, then we can choose classical stable solutions
		$u_j$ in $B_2$ with positive phases $\Omega_j$, free boundaries
		$\Gamma_j$ and points $x_j\in\Omega_j\cap B_1$ such that
		\[
		0\in\Gamma_j,\qquad M_j:=|D^2u_j(x_j)|\longrightarrow\infty .
		\]
		By applying \cite[(3)]{KW} to $u_j(2x)/2$ in $B_1$, we have
		$|Du_j|\leq C_n$ in $\Omega_j\cap B_1$. Since $u_j(0)=0$ and
		$u_j(x_j)>0$, we can define $a_j=\max\{t\in[0,1]:u_j(tx_j)=0\}$.
		If $a_j<t\leq1$, then $tx_j\in\Omega_j\cap B_1$. Hence
		\[
		u_j(x_j)=\int_{a_j}^1 Du_j(tx_j)\cdot x_j\,dt
		\leq C_n(1-a_j)|x_j|\leq C_n .
		\]

		Let $d_j=\operatorname{dist}(x_j,\Gamma_j)$. Since
		$d_j\leq |x_j|<1$, we have $\overline{B_{d_j}(x_j)}\subset B_2$.
		Since $\Gamma_j$ is relatively closed in $B_2$, there exists
		$z_j\in\Gamma_j$ such that $|x_j-z_j|=d_j$. Since
		$B_{d_j}(x_j)\subset\Omega_j$, by the interior Hessian estimate
		for harmonic functions and Harnack's inequality, we have
		\[
		d_j^2 M_j\leq C_n\sup_{B_{d_j/2}(x_j)}u_j
		\leq C_n u_j(x_j)\leq C_n .
		\]
		Thus $d_j\to0$ and $|z_j|\leq |x_j|+d_j<1+d_j$.
		After passing to a subsequence, we may assume that
		\[
		d_j+\frac1{M_j}\leq j^{-4j},\qquad |z_j|<\frac32,\qquad j\geq3 .
		\]

		Let's choose $r_j$ such that $d_j/r_j\to0$, $r_j M_j\to\infty$
		and any limit of the rescaled solutions is one-homogeneous.
		For $0<r\leq1/4$, let
		\[
		W_j(r)=\frac1{r^n}\int_{B_r(z_j)}
		\bigl(|Du_j|^2+\mathbf 1_{\Omega_j}\bigr)\,dx
		-\frac1{r^{n+1}}\int_{\partial B_r(z_j)}u_j^2\,dS .
		\]
		Since $B_{1/2}(z_j)\subset B_2$, by applying \cite[(3)]{KW} to
		$2u_j(z_j+x/2)$ in $B_1$, we have
		$|Du_j|\leq C_n$ in $\Omega_j\cap B_{1/4}(z_j)$. Since $u_j(z_j)=0$,
		as above we have $0\leq u_j(x)\leq C_n|x-z_j|$ in $B_{1/4}(z_j)$.
		Thus
		\[
		-C_n^2|\partial B_1|\leq W_j(r)\leq (1+C_n^2)|B_1| .
		\]
		Since $u_j$ is stationary, by the Weiss monotonicity formula
		\cite[(4.2)--(4.3)]{FRS}, $W_j$ is nondecreasing. For each fixed $j$,
		let $\rho_i=j^{-2i}$ for $1\leq i\leq j+1$. Since
		\[
		\sum_{i=1}^j\bigl(W_j(\rho_i)-W_j(\rho_{i+1})\bigr)
		=W_j(\rho_1)-W_j(\rho_{j+1})\leq C_n ,
		\]
		there exists $i_j\in\{1,\ldots,j\}$ such that
		$W_j(\rho_{i_j})-W_j(\rho_{i_j+1})\leq C_n/j$.
		Let $r_j=\rho_{i_j}/j$. Since $\rho_{i_j+1}=\rho_{i_j}/j^2$, we have
		\[
		0\leq W_j(jr_j)-W_j(r_j/j)\leq\frac{C_n}{j} .
		\]
		Since $j^{-2j-1}\leq r_j\leq j^{-3}$, we have
		\[
		\frac{d_j}{r_j}+\frac1{r_jM_j}
		\leq j^{2j+1}j^{-4j}=j^{1-2j}\longrightarrow0 .
		\]

		Let
		\[
		v_j(y)=\frac{u_j(z_j+r_jy)}{r_j},\qquad
		q_j=\frac{x_j-z_j}{r_j},\qquad A_j=\{v_j>0\}.
		\]
		Since $jr_j\leq j^{-2}<1/4$, by Subsection~\ref{subsec:2-2},
		$v_j$ is a classical stable solution in $B_j$ with $0\in\partial A_j$.
		By the gradient bound in $B_{1/4}(z_j)$ and the weak gradient
		identity preceding \eqref{eqn:1-4}, we have
		$\|Dv_j\|_{L^\infty(B_j)}\leq C_n$. Thus $v_j$ is Lipschitz
		continuous in $B_j$. Since
		$|q_j|=d_j/r_j\to0$, for all sufficiently large $j$ we have
		\[
		B_{|q_j|}(q_j)=\frac{B_{d_j}(x_j)-z_j}{r_j}\subset A_j\cap B_1,
		\qquad |D^2v_j(q_j)|=r_j|D^2u_j(x_j)|=r_jM_j\to\infty .
		\]

		\smallskip
		\noindent\textbf{Application of Theorem~\ref{thm:general-gradient}.}
		By \cite[Lemma 4.6]{FRS}, after passing to a subsequence, we have
		a Lipschitz continuous stationary stable solution $V$ in $\mathbb R^n$.
		Let $A=\{V>0\}$. By the same lemma, we have
		\[
		v_j\to V\quad\text{locally uniformly and strongly in }
		H^1_{\mathrm{loc}}(\mathbb R^n),\qquad
		\mathbf 1_{A_j}\to\mathbf 1_A\quad\text{in }L^1_{\mathrm{loc}}(\mathbb R^n).
		\]
		Since $0\in\partial A_j$, by the local Hausdorff convergence of the
		free boundaries, we have $0\in\partial A$.

		Let's prove that $V$ is one-homogeneous. Let $0<s<t$. If $j$ is
		sufficiently large, then $1/j<s<t<j$. Let $s\leq r\leq t$.
		By changing variables $x=z_j+r_jy$, we have
		\[
		W_j(r_jr)=\frac1{r^n}\int_{B_r}\bigl(|Dv_j|^2+\mathbf 1_{A_j}\bigr)\,dy
		-\frac1{r^{n+1}}\int_{\partial B_r}v_j^2\,dS_y .
		\]
		Indeed, since $u_j(z_j+r_jr\theta)=r_jv_j(r\theta)$, we have
		\[
		\begin{aligned}
		\frac1{(r_jr)^{n+1}}\int_{\partial B_{r_jr}(z_j)}u_j^2\,dS_x
		&=\frac{r_j^2(r_jr)^{n-1}}{(r_jr)^{n+1}}
		\int_{\mathbb S^{n-1}}v_j(r\theta)^2\,dS_\theta\\
		&=\frac1{r^2}\int_{\mathbb S^{n-1}}v_j(r\theta)^2\,dS_\theta
		=\frac1{r^{n+1}}\int_{\partial B_r}v_j^2\,dS_y .
		\end{aligned}
		\]
		Since $|Dv_j|\leq C_n$ almost everywhere in $B_j$, for $s\leq a<b\leq t$ we have
		\[
		\int_{B_b\setminus B_a}\bigl(|Dv_j|^2+\mathbf 1_{A_j}\bigr)\,dy
		\leq (1+C_n^2)|B_1|(b^n-a^n),\quad
		|v_j(b\theta)-v_j(a\theta)|\leq C_n(b-a)
		\]
		for any $\theta\in\mathbb S^{n-1}$. Since $v_j(0)=0$, we have
		$|v_j(r\theta)|\leq C_n t$. Hence both terms in $W_j(r_jr)$ are
		Lipschitz continuous in $r$ on $[s,t]$.
		By applying \cite[(4.3)]{FRS} to $v_j$ and using polar coordinates,
		we have
		\[
		\begin{aligned}
		2\int_{B_t\setminus B_s}\frac{|v_j-y\cdot Dv_j|^2}{|y|^{n+2}}\,dy
		&=2\int_s^t\frac1{r^{n+2}}\int_{\partial B_r}
		|v_j-y\cdot Dv_j|^2\,dS_y\,dr\\
		&=W_j(r_jt)-W_j(r_js)\\
		&\leq W_j(jr_j)-W_j(r_j/j)\leq\frac{C_n}{j} .
		\end{aligned}
		\]
		By the strong convergence in $H^1(B_t)$, we have
		\[
		\begin{aligned}
		\|V-y\cdot DV\|_{L^2(B_t\setminus B_s)}
		&\leq\|V-v_j\|_{L^2(B_t)}+t\|DV-Dv_j\|_{L^2(B_t)}\\
		&\quad+\left(\frac{C_n t^{n+2}}{2j}\right)^{1/2}
		\longrightarrow0 .
		\end{aligned}
		\]
		By taking $s=1/m$ and $t=m$ for $m=2,3,\ldots$, we obtain
		$V(y)=y\cdot DV(y)$ almost everywhere in $\mathbb R^n$.
		Since $V$ is differentiable almost everywhere, by polar coordinates
		and Fubini's theorem, for almost every $\theta\in\mathbb S^{n-1}$ we have
		\[
		\frac{d}{dr}\left(\frac{V(r\theta)}r\right)
		=\frac{r\theta\cdot DV(r\theta)-V(r\theta)}{r^2}=0
		\qquad\text{for almost every }r>0 .
		\]
		Since $V(r\theta)/r$ is locally Lipschitz continuous in $r>0$,
		we have $V(r\theta)=rV(\theta)$ for all $r>0$ and almost every
		$\theta$. By continuity, this equality holds for every $\theta$.
		Thus $V$ is one-homogeneous. By the above convergence, we know that
		$V\in\mathcal C_n$ in the notation of \cite[Proposition 4.8]{FRS}.
		By Subsection~\ref{subsec:2-2}, we have $2\leq n<n_*=7$.
		Hence by this proposition there exists a unit vector $e$ such that
		\[
		V(y)=(e\cdot y)_+\qquad\text{or}\qquad V(y)=|e\cdot y| .
		\]

		In both cases, $DV\in\{e,-e\}$ almost everywhere in $A$ and
		$DV=0$ almost everywhere outside $A$. For almost every $y\in A_j\setminus A$, we have
		\[
		\min\{|Dv_j-e|^2,|Dv_j+e|^2\}
		=|Dv_j|^2+1-2|Dv_j\cdot e|\leq |Dv_j-DV|^2+1 .
		\]
		Thus, by integrating on $A_j\cap A$ and $A_j\setminus A$ separately,
		for $j>4$ we have
		\[
		\begin{aligned}
		&\int_{A_j\cap B_4}\min\{|Dv_j-e|^2,|Dv_j+e|^2\}\,dy\\
		&\qquad\leq\int_{B_4}|Dv_j-DV|^2\,dy
		+\int_{B_4}|\mathbf 1_{A_j}-\mathbf 1_A|\,dy\longrightarrow0 .
		\end{aligned}
		\]
		Since $q_j\in A_j\cap B_2$ for all sufficiently large $j$, by
		applying \eqref{eq:two-slopes} in Theorem~\ref{thm:general-gradient}
		to $v_j$ in $B_4$, we have
		\[
		\begin{aligned}
		\varepsilon_j&:=\sup_{A_j\cap B_2}\min\{|Dv_j-e|,|Dv_j+e|\}\\
		&\leq C_n\left(\frac1{4^n}\int_{A_j\cap B_4}
		\min\{|Dv_j-e|^2,|Dv_j+e|^2\}\,dy\right)^{1/2}\longrightarrow0 .
		\end{aligned}
		\]

		\smallskip
		\noindent\textbf{The Hessian estimate.}
		For all sufficiently large $j$, we have $|q_j|<1/2$ and
		$\varepsilon_j<1$. Let $U_j$ be the connected component of
		$A_j\cap B_2$ containing $q_j$. Since $Dv_j$ is continuous in $U_j$
		and the two closed balls of radius $\varepsilon_j$ centered at
		$e$ and $-e$ are disjoint, there exists $e_j\in\{e,-e\}$ such that
		\[
		|Dv_j-e_j|\leq\varepsilon_j\qquad\text{in }U_j .
		\]
		If $\varepsilon_j=0$, then $Dv_j=e_j$ in $U_j$, which contradicts
		$|D^2v_j(q_j)|=r_jM_j>0$. Hence $\varepsilon_j>0$.

		Since the ball $B_{|q_j|}(q_j)\subset A_j\cap B_1$ is connected,
		it lies in $U_j$. Thus $0\in\overline{U_j}$ and since $v_j(0)=0$,
		we have $0\in\partial U_j$. Let $w_j=v_j$ in $U_j$ and $w_j=0$
		in $B_2\setminus U_j$.
		If $p\in\partial U_j\cap B_2$, then $p\in\partial A_j$, since any
		ball in $A_j\cap B_2$ meeting $U_j$ is contained in $U_j$. In a
		sufficiently small free boundary chart at $p$, the positive side is
		connected and meets $U_j$. Hence it is contained in $U_j$ and
		$w_j=v_j$ in this chart. Thus $w_j$ is a classical solution in $B_2$.
		By the argument preceding \eqref{eqn:1-4}, we have $w_j\in H^1(B_1)$
		and $Dw_j=\mathbf 1_{U_j}Dv_j$ almost everywhere in $B_1$.

		Let $N_j$ be the inward unit normal to $U_j$ at $0$. Since
		$Dw_j(y)\to N_j$ as $U_j\ni y\to0$, we have
		$|N_j-e_j|\leq\varepsilon_j$. Let's prove that for any
		$y\in U_j\cap B_1$, we have
		\[
		|w_j(y)-e_j\cdot y|\leq\varepsilon_j|y| .
		\]
		Let $a=\max\{t\in[0,1]:w_j(ty)=0\}$. Since $w_j(0)=0$
		and $w_j(y)>0$, we have $0\leq a<1$. If $a<t\leq1$, then
		$ty\in U_j$. By the gradient estimate in $U_j$, we have
		\[
		0<w_j(y)=\int_a^1 Dw_j(ty)\cdot y\,dt
		\leq(1-a)(e_j\cdot y+\varepsilon_j|y|).
		\]
		In particular, $e_j\cdot y+\varepsilon_j|y|>0$, so
		$w_j(y)\leq e_j\cdot y+\varepsilon_j|y|$.
		If $e_j\cdot y\leq\varepsilon_j|y|$, then
		$w_j(y)\geq e_j\cdot y-\varepsilon_j|y|$. Otherwise, we have
		\[
		N_j\cdot y\geq e_j\cdot y-\varepsilon_j|y|>0 .
		\]
		In coordinates with last unit vector $N_j$, let $y=(y',y_n)$.
		Since $\partial U_j$ is smooth at $0$, near $0$ we can write
		$U_j=\{x_n>g_j(x')\}$, where $g_j(0)=0$ and $Dg_j(0)=0$.
		For this fixed $j$ and $y$, we have
		\[
		ty_n-g_j(ty')=tN_j\cdot y+o(t)>0
		\qquad\text{for all sufficiently small }t>0 .
		\]
		Hence $ty\in U_j$ for all sufficiently small $t>0$. If $a>0$,
		let $t_0=\min\{t\in(0,1]:w_j(ty)=0\}$. Then $0<t_0\leq a$ and
		$ty\in U_j$ for $0<t<t_0$. Hence
		\[
		0=w_j(t_0y)=\int_0^{t_0}Dw_j(ty)\cdot y\,dt
		\geq t_0(e_j\cdot y-\varepsilon_j|y|)>0 ,
		\]
		which is impossible. Hence $a=0$ and by integrating from $0$ to
		$1$, we obtain $w_j(y)\geq e_j\cdot y-\varepsilon_j|y|$.

		In coordinates with last unit vector $e_j$, for all sufficiently large
		$j$ we have
		\[
		\|w_j-y_n\|_{L^\infty(\{w_j>0\}\cap B_1)}
		=\|w_j-e_j\cdot y\|_{L^\infty(U_j\cap B_1)}
		\leq\varepsilon_j\leq\varepsilon_\circ(n).
		\]
		Here $\varepsilon_\circ(n)$ is the constant in \cite[Lemma 3.7]{CFFS}.
		Since $q_j\in U_j\cap B_{1/2}$, by applying this lemma to $w_j$
		with $k=2$, we have
		\[
		r_jM_j=|D^2v_j(q_j)|=|D^2w_j(q_j)|
		\leq\sup_{U_j\cap B_{1/2}}|D^2w_j|\leq C_n\varepsilon_j ,
		\]
		which contradicts $r_jM_j\to\infty$. By rescaling, we obtain the
		first estimate in \eqref{eq:local-hessian}.

		If $x\in\Gamma\cap B_R(x_0)$, let $\tau_1,\ldots,\tau_{n-1}$
		be an orthonormal tangent basis at $x$. Since $Du=N$ on
		$\Gamma$, we have $D_{\tau_i}N=D^2u\,\tau_i$. By continuity
		of the positive-side Hessian and the first bound in
		\eqref{eq:local-hessian},
		\[
		|\mathrm{II}_\Gamma(x)|^2
		=\sum_{i,\ell=1}^{n-1}|D_{\tau_i}N\cdot\tau_\ell|^2
		=\sum_{i,\ell=1}^{n-1}|D^2u(x)\tau_i\cdot\tau_\ell|^2
		\leq |D^2u(x)|^2\leq \frac{C_n^2}{R^2}.\qedhere
		\]
	\end{proof}

	\noindent \section*{Acknowledgments}
	
	Z. Du, C. Gui, W. Yang and M. Zhao were supported by the National Natural Science Foundation of China (Grant No. 12531010). C. Gui was also supported by University of Macau research grants CPG2024-00016-FST, CPG202500032-FST, CPSRG20263-0002711-FST, MYRG-GRG2023- 00139-FST-UMDF, UMDF Professorial Fellowship of Mathematics, Macao SAR FDCT0003/2023/RIA1 and Macao SAR FDCT0024/2023/RIB1.  K. Wang was supported by the National Key R\&D Program of China under grant 2022YFA1005602 and by NSFC grants 12425108 and 12221001. The research of W. Yang is partially supported by National Key R\&D Program of China 2022YFA1006800, FDCT No. 0070/2024/RIA1, Multi-Year Research Grant No. MYRG-GRG2026-00034-FSC, MYRG-GRG202500051-FST and UMDF-TISF/2025/006/FST.  M. Zhao was also supported by the Sichuan Province Science and Technology Program (Grant No. 2025ZYD0157).

	\noindent\textbf{Declaration of generative AI and AI-assisted technologies.}
	The authors used ChatGPT and Codex (OpenAI) to help prepare and revise
	the manuscript and to fill in details of the computations. They also
	used qmd-prover with Codex to help check the proofs.
	The authors devised the
	proof strategy, critically revised and verified the mathematical
	arguments, and take full responsibility for the final manuscript.

\end{document}